\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb,mathtools}
\usepackage[a4paper,textwidth=146mm,textheight=229mm,centering,headsep=6mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,65,91}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Haozun Huang},pdftitle={Local smoothing for the wave equation on real-analytic manifolds and sharp compression in negative curvature},
 pdfkeywords={local smoothing, wave equation on closed manifolds, fixed real-analytic metrics, sharp smooth negative-curvature obstruction, odd dimension, Sogge's local smoothing problem, geodesic flow, nonlinear wave equations}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diver}{div}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Local smoothing on analytic manifolds]{Local smoothing for the wave equation on real-analytic manifolds and sharp compression in negative curvature}
\author{Haozun Huang}
\date{23 December 2026 \quad Version 1.0.0}
\thanks{ORCID \href{https://orcid.org/0009-0001-3656-0400}{0009-0001-3656-0400}.
\enspace\href{https://github.com/u5n}{github.com/u5n}.}
\newcommand{\cT}{\mathcal T}
\newcommand{\Pe}{P_g}
\newcommand{\HH}{\mathcal H}
\newcommand{\DL}{\mathcal D}
\newcommand{\ls}{\lesssim_{\!*}}
\newcommand{\gs}{\gtrsim_{\!*}}
\begin{document}
\begin{abstract}
For the wave equation on closed manifolds of odd dimension at least
three, every fixed real-analytic metric gives a strict improvement
in Sogge's local smoothing problem throughout the range where
compression dominates focusing. In dimension three the loss at
$p=3$ is strictly less than $1/12$ for each such metric, yet its
supremum over strictly negatively curved analytic metrics in any
smooth neighborhood of a closed hyperbolic metric is $1/12$. A single smooth metric of
strictly negative curvature in that neighborhood realizes the
compression exponent at every sufficiently high frequency.
The gain is quantified by a finite type of the geodesic flow.
Near saturation would force the original wave to carry substantial
square mass near an analytic image of positive codimension.
We exclude this by an incidence estimate with a free choice of
direction at each initial point. The distinction persists for
solution maps of cubic and quintic nonlinear wave equations.
\end{abstract}
\maketitle

\section{The compression bound and its attainment}\label{intro}

A wave can focus at a point for any metric. A different obstruction
arises when rays from a set of positive volume travel together
in a thin region for a fixed time. We ask which metrics can
realize the full loss predicted by this second mechanism.

Let $(M,g)$ be closed Riemannian of dimension $n\ge3$, $\Pe=\sqrt{-\Delta_g}$, and fix
a real $\psi\in C^\infty_c((1/2,2))$ equal to one near one,
$|\psi|\le1$.
Put
\[
 U_N f=e^{-it\Pe}\psi(\Pe/N)f,\qquad
 A_p(g,N,a)=\|U_N\|_{L^p(M)\to L^p([a,2a]\times M)} .
\]
Here and below $N\ge2$, $2\le p<\infty$. Let $s_p(g)$ be the infimum
of $s$ such that for all sufficiently small fixed $a>0$ and every
$\eps>0$, $A_p\le C_{a,\eps,g,p}N^{s+\eps}$. We take the data
at $t=0$. Constants for different metrics need not agree. Write
\[
 d_p=\frac12-\frac1p,\quad b_p=nd_p-\frac12,\quad
 p_0=\frac{2n}{n-1},\quad k=\lfloor(n-1)/2\rfloor .
\]
The two lines $b_p$ and $k d_p/2$ intersect at $p_+$, where
\[
 p_+=\begin{cases}
 2+8/(3n-3)& n\text{ odd},\\
 2+8/(3n-2)& n\text{ even}.
 \end{cases}
\]
We call $b_p$ the focusing exponent and $k d_p/2$ the compression
exponent. For odd $n$ the smooth upper bound is their maximum.

\subsection{Fixed metrics and families}
Write $G(x,v,t)$ for the geodesic starting at $x$ in the unit
direction with angular coordinates $v$ in an analytic local frame.
In finitely many enlarged coordinate boxes an integer $m\ge1$
is admissible if, on a common short time interval,
\[
 |\{t:|\det(G_x+G_v A)|<\eta\}|\le C\eta^{1/m}\quad(0<\eta<1)
\]
uniformly in $x,v$ and every real $(n-1)\times n$ matrix $A$.
Lemma~\ref{noether} supplies such an $m$ for each analytic metric.

\begin{main}[Analytic improvement]\label{anal}
Let $n=2l+1$ and let $g$ be real analytic. For any admissible $m$ set
\[
 c_n(m)=\frac{10^{-12(n+2)}}{100(n+1)^{21}(m+3)} .
\]
On a sufficiently short interval containing zero,
\begin{equation}\label{strict}
 \|U_Nf\|_{p_0}\le C_g
 N^{(n-1)d_{p_0}/4-c_n(m)}\|f\|_{p_0}.
\end{equation}
In particular, for $2<p<p_+$,
\begin{equation}\label{interpolate}
 s_p(g)\le\frac{n-1}4 d_p-c_n(m)
 \min\left(\frac{d_p}{d_{p_0}},
 \frac{d_{p_+}-d_p}{d_{p_+}-d_{p_0}}\right).
\end{equation}
At $p_+$ one has $s_{p_+}(g)=b_{p_+}$. No sign condition on
sectional curvature is needed.
\end{main}

In dimension three, $s_3(g)\le 1/12-c_3(m)$. A common bound on
the type gives a common gain in exponent, with constants and
time intervals allowed to vary.

\begin{main}[Compression near a hyperbolic metric]\label{counter}
Let $(M,g_0)$ be closed hyperbolic. Every smooth neighborhood of
$g_0$ contains a smooth strictly negatively curved metric $g_*$ with
\[
 A_p(g_*,N,a)\gtrsim_{a,p,g_*}N^{kd_p/2}
\]
for every sufficiently small fixed $a$ and all large $N$. For odd
$n$ this one metric satisfies
\begin{equation}\label{smoothline}
 s_p(g_*)=\max\{kd_p/2,b_p\}\qquad(2\le p<\infty).
\end{equation}
In any such neighborhood the supremum of $s_p$ over analytic
strictly negatively curved metrics has the same value when $n$ is
odd.

For a family depending on frequency suppose $g_N$ is uniformly elliptic, bounded in
every smooth norm, and $\|g_N-g_0\|_{C^{100(n+1)}}\le C_0 N^{-\gamma}$.
For the next upper bound assume the cone square function estimate
of Temur \cite[Theorem 1 and Corollary 17]{Tem} with the inputs of
his Section 3. Writing $\Lambda=\log(4N)$, one has
\begin{equation}\label{phasebound}
 A_p(g_N,N,a)\lesssim N^{\max(0,b_p)}
 \begin{cases}
 \Lambda^{C_{n,\gamma}}&\gamma>1/2,\\
 \exp(C(1+\log\Lambda)^2)&\gamma=1/2 .
 \end{cases}
\end{equation}
For $0\le\gamma<1/2$ there exist smooth families in this class with
$A_p\gtrsim_a N^{(1/2-\gamma)kd_p}$. Under the stated cone
estimate the boundary for the appearance of a positive power loss
for $2<p\le p_0$ is $1/2$. The lower bounds and the fixed-metric comparison are independent of the cone estimate.
\end{main}

For example, among strictly negatively curved analytic metrics
in each such three-dimensional neighborhood the supremum of
$s_3$ is $1/12$ and is unattained. In Section~\ref{metric} each
analytic metric is fixed before the high-frequency limit.
The lower bound for $\gamma<1/2$ uses selected smooth families
whose amplitude varies with $N$.

\subsection{From trajectories to square mass}
Use small analytic coordinate boxes,
with fixed larger boxes for the flow. A set has format $D\ge2$ if
it is a Boolean combination of sign conditions on at most $D$
polynomials of degree at most $D$. We put no restriction on their
coefficients. Use closed parameter boxes for $G$ with analytic
extensions across the boundaries.
\begin{main}[Mass on sets of controlled format]\label{anti}
Let $g$ be analytic in dimension $n\ge2$. Let $S$ have format
$D$ in a space-time box with $0\le t\le a$ and volume
$V=|S|\le1$. Define
\[
 H_S(x)=\sup_v\int_0^a\ind_S(t,G(x,v,t))\dd t .
\]
For an admissible $m$, and $0<\lambda\le a\le1$,
\begin{equation}\label{geom}
 |\{H_S>\lambda\}|
 \le C[D\log(2/V)]^C V\lambda^{-m-1}.
\end{equation}
The right side is zero by continuity if $V=0$. For any integer
$q>\max(3,m+1)$,
\begin{equation}\label{mass}
 \iint_S|U_N f|^2\dd t\,dV_g
 \le C[D\log(2N)]^C(V+N^{-1/8})^{1/q}\|f\|_3^2 .
\end{equation}
\end{main}

The supremum in \eqref{geom} is inside the norm. Thus the direction
can change independently at every initial point. In the application
we cannot prescribe $S$ before seeing the wave, and we need the
constant to be independent of the coefficients of its description.

\subsection{Applications and comparison bounds}
Put $D_g=(1-\Delta_g)^{1/2}$,
$W^{b,p}=D_g^{-b}L^p$, and take an inhomogeneous smooth spectral
partition $\Delta_j$, $j\ge0$, with frequency $2^j$. Define
\[
 \|(f,g_1)\|_{\DL^{s,\alpha}}^2
 =\sum_{j\ge0}2^{2js}(1+j)^{2\alpha}
  (\|\Delta_j f\|_3^2+2^{-2j}\|\Delta_jg_1\|_3^2).
\]
In dimension three set
\[
 X_d=L^3_tW^{\sigma,3}_x\cap L^d_tW^{a_d,3}_x,\qquad
 a_d=\sigma-1/3+1/d,\qquad
 \sigma=\begin{cases}5/12&d=3,\\7/8&d=5.\end{cases}
\]
Let $s(d,g)$ be the infimum of $s$ for which the classical solution
map of $u_{tt}-\Delta_g u=\pm u^d$ extends near zero as a $C^1$
map of real data from $\DL^{s,0}$ to $X_d$ on some fixed $[0,T]$.
\begin{main}[Regularity of the solution map]\label{nlw}
For the infima $s(d,g)$ on the metrics of Theorem~\ref{counter} in dimension three we have
\[
\begin{array}{c|cc}
 &g_0&g_*\\ \hline
 d=3&5/12&1/2\\
 d=5&7/8&23/24
\end{array}
.
\]
For a closed analytic three-manifold,
$s(d,g)\le \sigma+1/12-c_3(m)$. Above the respective bounds the maps are
locally real analytic. On $g_0$, at $s=\sigma$, $\alpha=2/3$
suffices and $\alpha\ge1/3$ is necessary. The exponent $1/3$
suffices on the subspace of radial data supported in a sufficiently
small ball about a common center.
\end{main}
The two thresholds concern extension into $X_d$ with the prescribed
spectral data norm. The quintic equation retains its energy scaling.

\begin{main}[Even-dimensional comparison from Schippa and Wang]\label{even}
Let $n\ge4$ be even and $g$ smooth. Then
\begin{align}
 s_p(g)&\le (n-2)d_p/4,\qquad 2\le p\le 2+8/(3n+2),\label{low}\\
 s_{p_+}(g)&\le (n-2)d_{p_+}/4+
 \frac{2}{(n+2)(3n+2)} .\label{evhigh}
\end{align}
The first bound is sharp over metrics in any smooth neighborhood
of a hyperbolic metric. In dimension four \eqref{evhigh} is $2/21$,
leaving an exponent gap of $1/42$ above the focusing bound.
\end{main}

\subsection{Relation to recent work}
Gan, He, Li and Wu \cite[Theorem 1.3]{G} give the odd-dimensional
smooth bound at $p_+$ and above. Interpolation with $L^2$ gives
the compression line below $p_+$. We prove the metric version of
their endpoint density estimate \cite[Theorem 7.1]{G} using centered
windows and weighted incidence counts. We use Wang's transverse
cover and interpolation \cite[Lemma 3.2 and Section 3.4]{W}.
His Theorem 2.4 rules out extrapolation of the density bound to
$p_0<p<p_+$ even for the Euclidean wave. In even dimensions the
scalar bounds of Theorem~\ref{even} follow by interpolation from
Schippa \cite[Section 9]{Sch} and Wang \cite[Theorem 2.3]{W}.
Section~\ref{evproof} keeps the density in the ball estimate.

The one-sided compression and high-order models of Minicozzi and
Sogge \cite[(2.8)]{MS} and the perturbations of Sogge, Xi and Xu
\cite[Theorems 5--6]{SXX} motivate Theorem~\ref{counter}. See also
\cite[Proposition 4.1]{BHS} for the oscillatory integral connection.
Here the localization to a spectral annulus works for every
sufficiently short fixed observation interval on one closed manifold.
Chen et al.\ \cite[Theorems 2.8, 2.9 and 4.6]{Chen} use analytic
sublevel estimates and nonconcentration near algebraic sets.
Ballesta-Yag\"ue et al.\ \cite[Theorem 1.9]{Ball} treat the passage
from maximal estimates to oscillatory integrals for arbitrary
signature. The reduced distance operator in \cite[(2.22)]{DGG}
takes data on a cross section. Here the input occupies the full
manifold, and $G(x,v,0)=x$ controls the finite type for every metric
in the analytic class. Du's examples \cite[Theorem 2.2]{Du} for
general curves illustrate the difficulty of fractional compression.

At constant curvature the logarithm in \eqref{flat} comes from
OpenAI \cite[Theorem 1.2 and (7.3)]{O}. Wang and Yan
\cite[Theorems 1.2 and 3.2]{WY} transfer Euclidean estimates to the
shifted wave on hyperbolic space under their Hypothesis~1.1.
We retain the frequency logarithm for the unshifted wave on a
closed quotient. Temur's additional cone estimate enters at
\eqref{angular} for varying metrics. For earlier applications of
local smoothing to nonlinear waves on surfaces see
\cite[Theorem 6.3 and Proposition 6.5]{LRSY}.

\subsection{Proof architecture}
A large norm need not have a level set of low polynomial complexity.
Instead Proposition~\ref{nested} retains the mass of the original
wave on an outer family of cubes. Inside it, successive selections
leave enough directions to escape each prescribed plane.
Section~\ref{motion} fixes auxiliary geodesics and varies $l+2$
times. A single polynomial approximation of the resulting map
covers many distinct outer cubes. Summing \eqref{realmass} on
them gives \eqref{contr}, which contradicts Theorem~\ref{anti}.

\section{Local coordinates and the focusing test}\label{param}
Set $h=N^{-1}$. We keep the initial phase fixed to preserve
the input norm. On finitely many nested coordinate patches the
functional calculus of $-h^2\Delta_g$ gives order-zero symbols for
the displacement and for $h$ times the velocity of $U_N f$.
The scalar functions are $\psi(\sqrt z)$ and
$-i\sqrt z\,\psi(\sqrt z)$, extended by zero across the origin.
Both symbols have compact frequency support away from zero up
to any prescribed order of the expansion. See \cite[Chapter 14]{Zw}.
In particular a smooth enlarged spectral projection has kernel
bounded by
\begin{equation}\label{kernel}
 C_L h^{-n}(1+d_g(x,y)/h)^{-L}
\end{equation}
with a further factor $h^{-1}$ per derivative. This follows in a
chart by integration by parts in the frequency variable. The
smoothing remainder has the same bounds by increasing the order.

A local term of the propagator is a sum over the two sheets of
\begin{equation}\label{fio}
 (2\pi h)^{-n}\iint e^{i(\phi(t,x,\xi)-y\cdot\xi)/h}
        a(t,x,\xi;h) f(y)\dd y\dd\xi .
\end{equation}
Here $\phi(0,x,\xi)=x\cdot\xi$,
$\phi_t=\pm|d_x\phi|_g$, and $\det\phi_{x\xi}\ne0$.
Indeed the equations for the Hamilton flow are smooth on a
slightly larger annulus. Inverting its spatial projection for
small time solves the eikonal equation and gives the mixed rank.
The two initial amplitudes are determined by a matrix with rows
$(1,1)$ and $(i|\xi|_g,-i|\xi|_g)$. At each successive order the
same matrix gives initial values for transport along the rays.
The transport operator is
\[
 2\phi_t\partial_t-2\la d_x\phi,d_x\cdot\ra_g+
       (\partial_t^2-\Delta_g)\phi .
\]
The source at the next step is $i(\partial_t^2-\Delta_g)$ applied
to the preceding amplitude, with sign fixed by the phase convention.
The spatial support stays in the larger patch. After order $J$
the residual kernel has spatial $C^j$ norm $O(h^{J-n-j})$.
The energy bound for the forced wave, with fixed $j>n/2$, followed
by Sobolev embedding, makes the operator error $O(h^L)$ from
$L^1$ to $L^\infty$ for any fixed $L$ on increasing $J$.
These estimates are uniform on smoothly bounded elliptic families.

\begin{lem}[Focusing]\label{focus}
For every smooth metric $s_p(g)\ge\max(0,b_p)$.
\end{lem}
\begin{proof}
For the nonnegative bound use an eigenfunction and take $N$ equal
to its eigenfrequency. For the other bound take $a<t_0<2a$ and
use data $e^{it_0\Pe}\overline\psi(\Pe/N)\delta_{x_0}$.
The diagonal kernel asymptotics give $L^2$ norm $O(N^{n/2})$.
For fixed nonzero $t_0$ the $L^\infty$ norm is
$O_a(N^{(n+1)/2})$. In fact write $\xi=\rho(\eta,1)$ in
\eqref{fio}. After removal of its linear part the angular Hessian
is, up to sign, $t_0$ times that of an elliptic norm restricted
to $(\eta,1)$, with $O(t_0^2)$ error. Stationary phase in $n-1$
variables gives the claim. Interpolation bounds the input by
$C_aN^{(n+1)/2-1/p}$. At $(t_0,x_0)$ the output is a positive
diagonal kernel of size at least $cN^n$. Its first derivatives are
$O(N^{n+1})$. A ball of radius $c'/N$ in space-time therefore gives
an output lower bound $c''N^{n-(n+1)/p}$. Taking the ratio proves
the lemma.
\end{proof}

\section{A finite type for arbitrary initial directions}\label{geometric}

Differentiating $G(x,v(x),t)$ at $Dv=A$ gives the Jacobian
\[
 J_A(t)=\det\big(G_x(x,v,t)+G_v(x,v,t)A\big).
\]
The identity $G(x,v,0)=x$ gives $J_A(0)=1$ even for arbitrarily
large $A\in\R^{(n-1)\times n}$.

\begin{defn}\label{type}
An integer $m\ge1$ is admissible on a fixed system of enlarged
boxes and a time interval if, uniformly in $x,v,A$,
\begin{equation}\label{sublevel}
 |\{t:|J_A(t)|<\eta\}|\le C\eta^{1/m}\qquad(0<\eta<1).
\end{equation}
Take the maximum over the finitely many boxes and sheets. The
constant may depend on the metric and on the system of boxes.
\end{defn}

\begin{lem}\label{noether}
Every fixed analytic metric admits a finite type on sufficiently
short intervals.
\end{lem}
\begin{proof}
Expand the determinant as a linear combination of finitely many
analytic functions $c_\nu(x,v,t)$ with coefficients given by minors
of $A$, including the constant minor. Normalize a general coefficient
vector $b$ to lie on the unit sphere. Include also parameters for
which $F=\sum b_\nu c_\nu$ vanishes identically in time.
At each point of the compact parameter and time set, the ideals
of real analytic germs generated by the successive initial
segments of $F,\partial_tF,\ldots$ stabilize by Noetherianity.
Thus $F^{(j)}$ is an analytic linear combination of its lower
derivatives on a neighborhood, also at a parameter giving the
zero function. Cover by finitely many smaller neighborhoods with
compact closures there. Differentiate each relation to a common
order $J$. Boundedness of the resulting coefficients gives
\[
 |F^{(J)}|\le C\sum_{i<J}|F^{(i)}|.
\]
The norm of $Z=(F,\ldots,F^{(J-1)})$ at every time is comparable
to its supremum by the two directions of Gronwall's inequality.
This argument survives rescaling the coefficients by any scalar.

For a nonzero member normalize $\sup |Z|=1$. On each of boundedly
many short intervals some derivative of order $i<J$ has modulus
bounded below, by the uniform upper bound for the next derivative.
If a sublevel set there has length $b_0>0$ and $i>0$, select
$i+1$ of its points at mutual distance at least $b_0/(3i+3)$.
Their divided difference is at most $C_i\eta b_0^{-i}$ in modulus
and equals the $i$th derivative at an intermediate point divided by
$i!$. For $i=0$ the small sublevel set is empty. Finally
$J_A(0)=1$, so the normalization of $Z$ can only decrease the
threshold. This proves \eqref{sublevel} with $m=\max(1,J-1)$.
\end{proof}

One cannot take $m<n-1$ even locally. At a fixed point and a
small interior time $t_0>0$, $B=G_x^{-1}G_v$ has rank $n-1$,
since $G_v=t_0\,\partial_v\dot G(0)+O(t_0^2)$. Choose $-A$
a left inverse of $B$. Then $I+BA$ has rank one, so multilinearity
gives $J_A(t)=O(|t-t_0|^{n-1})$. This forces the asserted bound
on $m$ by \eqref{sublevel}.

\subsection{Selection and multiplicity}
We recall four consequences of real algebraic decomposition in a
fixed number of variables \cite{BPR}. If the input has $L^{O(1)}$
polynomials of degree $L^{O(1)}$, the bounds below are $L^{O(1)}$.
One can use a sign-invariant cylindrical decomposition, projecting
coefficients and subresultants and then lifting the ordered real
roots. The number of elimination steps is fixed. A Boolean
description using an arbitrary subset of sign patterns can first
be reduced to the realized cells of this decomposition.

First, projections and quantifiers in a fixed number of additional
variables preserve these bounds. The number of components of a
one-dimensional fiber has the same bound. Second, a bounded
nonempty fiber admits a semialgebraic selection of this complexity.
In a one-dimensional projection take the left endpoint of the
first component if available, and otherwise an interior midpoint.
Repeat in the remaining coordinates. The selection is $C^1$ on
open pieces of full measure in the interior of the projected set.
The derivative graph can also be described by quantified difference
quotients.

Third, for a bounded selection $v(x)$ on those pieces $U$, one has
\begin{equation}\label{variation}
 \int_U |Dv|\le C L^C .
\end{equation}
Indeed, intersect the sign sets of each partial derivative with
lines parallel to its coordinate axis. Each line splits into at
most $CL^C$ intervals. On each interval of constant sign the
variation is at most twice the value bound. Summing and using
Fubini proves \eqref{variation}. Jumps across pieces are excluded.
Regular inverse images of a map between two spaces of the same
dimension are isolated in the open pieces. The fiber component
bound therefore controls their total multiplicity.

Finally, denote coordinatewise enlargement by $b$ by $S^{+b}$.
For $0<b<1$,
\begin{equation}\label{thick}
 |S^{+b}|\le |S|+C D^C b .
\end{equation}
Enlarge one coordinate at a time. Each interval or point in the
fiber contributes at most $2b$ of new length, and the intermediate
formats are polynomial in $D$.

\begin{proof}[Proof of \eqref{geom}]
For $V\ge\lambda$ use boundedness of the initial box. For
$0<V<\lambda$ choose $b=cVD^{-C_1}$ so that
$|S^{+b}|\le2V$. Approximate $G$ in $C^1$ on a fixed subdivision
by polynomials $P$ with error $\delta_0=(c' V/D)^B\le b$. Analytic
extension to slightly larger boxes gives degree
$O_g(B\log(2D/(c'V)))$. We can split the time interval a fixed
number of times, keeping at least a fixed proportion of the
occupation time on one piece. Estimate \eqref{sublevel} is still
used on the original interval.

Put $L=D(1+B)\log(2D/(c'V))$. Whenever a ray spends more than
$\lambda$ time in $S$, the polynomial ray stays in $S^{+b}$ for
an interval of length $\ell=c_2\lambda L^{-C_2}$, since its time
set has at most $CL^{C_2}$ components. On the projected set $E$
defined by
\[
 \exists v,\tau\quad
 \forall t\in(\tau,\tau+\ell),\qquad (t,P(x,v,t))\in S^{+b}
\]
with all variables in their boxes and the test interval contained
in the chosen time piece, select $v(x),\tau(x)$. Discard the
exceptional lower-dimensional pieces. By \eqref{variation} we
can remove a set of measure at most $V$ and impose
$|Dv|\le CL^{C_3}/V$. On the retained parts of the open pieces
the chain rule and multilinearity give
\[
 |\det D_x[P(x,v(x),t)]-J_{Dv(x)}(t)|
 \le C\delta_0(1+|Dv|)^n.
\]
Choose $\eta=c_3\ell^m$ so that the exceptional times in
\eqref{sublevel} have length at most $\ell/2$. The right side of
the last display is at most $\eta/2$ provided
\[
 C(c' V/D)^B L^{nC_3+mC_2}\le c_4 V^{n+m}.
\]
All complexity exponents were independent of $B,c'$. Thus first
take $B$ large and then $c'$ small, using $\lambda>V$.

At each retained point the selected polynomial map has determinant
of modulus at least $\eta/2$ during at least $\ell/2$ units of the
selected interval. Apply the area formula at each fixed time to
the regular part of this map. This is legitimate by exhausting the
open pieces by countably many Lipschitz pieces and disjointifying.
The multiplicity bound and time integration give
\[
 (|E|-V)\ell\eta/4\le C L^C|S^{+b}|\le 2C L^C V.
\]
Substitution proves the claim after summation over the fixed
subdivision. For a null set use an arbitrary positive upper bound
for $V$ in the proof and let it decrease to zero.
\end{proof}

For $q>m+1$, integration of distribution functions gives
\begin{equation}\label{stronggeom}
 \|H_S\|_q\le C_q[D\log(2/V)]^{C_q}V^{1/q}.
\end{equation}
For the purpose of measurability one may take the outer measure
in the selection proof. The ray integral is Borel in $(x,v)$ and
the projected strict superlevel sets are universally measurable.
If each ray is translated in space by $w$ and averaged against
a fixed probability measure in $w$, the same estimate follows by
taking the supremum inside the average and using Minkowski.
For a single fixed globally subanalytic family of sets, one may
instead select directly for the analytic map. Definable choice,
cell decomposition and uniform finiteness in the restricted analytic
structure give bounded multiplicity and interval count. There is
then no polynomial approximation or derivative truncation, and
the bracket in \eqref{geom} can be omitted.

\subsection{From trajectories to the true wave}
We give the details needed for a family of sets depending on $h$.
Put $b_1=h^{1/8}$. Smooth the indicator of $S^{+2b_1}$ with a
probability kernel supported at radius $b_1$, obtaining a function
$B$ equal to one on $S$, supported in $S^{+3b_1}$, with derivatives
of order $j$ bounded by $C_j b_1^{-j}$. Write $\Phi_t$ for the
Hamilton flow and $\pi$ for base projection. Put
\begin{align*}
 a_0(x,\xi)&=|\psi(|\xi|_g)|^2\int_0^a B(t,\pi\Phi_t(x,\xi))\dd t,\\
 Q(x)&=\sup_v\int_0^a B(t,G(x,v,t))\dd t .
\end{align*}
Then $0\le a_0\le Q$, and $Q$ is Lipschitz with constant at most
$C b_1^{-1}$ by using a common local frame for directions. Smoothing
$Q$ at scale $b_1^2$ and adding $Cb_1$ gives a majorant $Q_+$
within $O(b_1)$ of $Q$, with derivative bounds $C_j h^{-j/4}$.

Work on half-densities and use local Weyl quantizations
patched by cutoffs whose squares sum to one. Pure position symbols
then act by multiplication. For symbols with the latter derivative
bounds, composition has leading error $O_{2\to2}(h^{1/2})$, and
a nonnegative real symbol is bounded below after quantization by
$-Ch^{1/2}$. These forms of the symbolic calculus and sharp
G\r{a}rding inequality follow by scaling both position and frequency
by $h^{1/4}$, with effective parameter $h^{1/2}$, in
\cite[Chapters 4, 9 and 11]{Zw}.

Between spectral cutoffs replace $h\Pe$ by $\rho(h\Pe)$, where
$\rho$ is compactly supported away from zero and equals the identity
near $\supp\psi$. This replacement is exact. Its principal symbol
is $\rho(|\xi|_g)$, with fixed smooth correction symbols. Compose
the two spectral multipliers with $B(t)$ and transport the principal
symbol for times $0\le s\le t$. The derivative bounds persist. In
the commutator divided by $h/i$ the second-order error costs at most
$h h^{-2/4}$ since only the transported factor varies at small
scale. The subprincipal error is $O(h^{1-1/4})$. Integrating the
commutator along the unitary group gives
\begin{align*}
 \iint_S |U_N f|^2
 &\le \la {\rm Op}_h(a_0)f,f\ra+O(h^{1/2})\|f\|_2^2\\
 &\le \int Q|f|^2\dd V_g + O(b_1)\|f\|_2^2 .
\end{align*}
For a localized term in \eqref{fio} one can insert initial
order-zero cutoffs and a smooth amplitude. Composition with its
adjoint gives the same ray integral with a bounded weight inside
it, accounting for amplitude and changes of density. Compose
at each time with the inverse propagator on that sheet. The graph
becomes the diagonal and stationary phase gives an order-zero
input operator with uniform fixed-time symbol bounds. Its
principal symbol enters the quadratic form by its squared modulus.
The extra compositions cost $O(h^{1/2})$ by the same calculus.
A reversed sheet or a negative time interval uses the reversed
initial directions, already included in the supremum. Thus the
same majorant applies with a constant.

Now $Q\le H_{S^{+3b_1}}$. Use \eqref{thick} and
\eqref{stronggeom} with a volume upper bound $V+CD^C b_1$,
using unitarity if it exceeds a fixed constant. On a bounded patch
$L^q\subset L^3$. H\"older's inequality with $|f|^2$ proves
\eqref{mass} and finishes Theorem~\ref{anti}.

\section{Packets and two changes of scale}\label{wavepackets}

In Sections~\ref{wavepackets}--\ref{motion} we take $n$ odd.
We write $p=p_0$, $q=2(n+1)/(n-1)$ and
\begin{equation}\label{params}
\begin{split}
 \kappa&=\frac{10^{-12(n+2)}}{(n+1)^{20}(m+3)},\quad
 K\asymp N^\kappa,\quad c=\kappa/(100(n+1)),\\
 \eta&=10^4(n+1)^3\kappa,\qquad
 \zeta=10^6(n+1)^4\kappa,\qquad h_*=l+2.
\end{split}
\end{equation}
The dyadic angular parameter is $K$. Along our sequence
$N\to\infty$, $\ls$ allows $N^{o(1)}$, hence no fixed power of $K$.

\subsection{A normalization with bounded input}
Suppose \eqref{strict} fails. First replace the data by a spectral
enlargement equal to one on the relevant annulus. By
\eqref{kernel} its supremum is at most $CN^{n/p}$ times the
original norm. Discard heights below $N^{-10(n+1)}$ times that
norm using the $O(N^{n/2})$ bound from $L^2$ to $L^\infty$.
There are $O(\log N)$ dyadic height ranges left. The triangle
inequality and H\"older in the finite sum select one range
retaining the lower bound up to a logarithm. Divide by its upper
height. Thus $|f|\le1$, $|\supp f|=v\lesssim1$, $\|f\|_2^2\le v$.
We can suppose $v\ge N^{-100(n+1)^2}$, since otherwise the same
$L^2$ bound is smaller than the required lower bound times $v^{1/p}$.

Take one initial and output chart and one sheet retaining the
estimate. By conjugation we may work at nonnegative times.
Write $u$ for this localized term on the bounded height layer,
before rephasing. Its symbol costs at each required fixed order
are $N^{o(1)}$ by the choices below. Use a ball in scaled coordinates,
writing $U$ for this same output at unit frequency on the ball
$B_R$ and $F$ for its input. In the notation of \cite[Sections 3--4]{G}
the large parameter is $\lambda=N^{1+o(1)}$ and $R=N^{1-o(1)}$.
One such ball satisfies
\begin{equation}\label{near}
 \int_{B_R}|U|^p\gs N^{-pc}\HH,\quad
 \HH=R^{n+1+1/4}v,\qquad E^2=\|F\|_2^2\ls R^nv .
\end{equation}
Indeed $p(n-1)d_p/4=1/4$, and only $N^{o(1)}$ balls are needed.
Below we show that the wave packet density of $F$ on this ball is
$\ls1$, including when the ball is off center.

Here is the choice of constants in this normalization. For fixed
small $\epsilon_i\downarrow0$ make the auxiliary choices of
Section~\ref{direct}, with inflation $\delta_i$ and sufficiently
many derivatives. Use an initial linear change of frame and a dual
frequency change. At time zero the spatial gradient is linear in
frequency. At small time its nonlinear derivatives are $O(t)$.
At the central frequency shear off the linear part of the
Hamiltonian and normalize its transverse Hessian by a linear
change. Shrinking the angular patch gives the small perturbations
of the rank and curvature conditions of \cite[Section 3.2]{G}.
On further output patches write $z=z_c+rZ$, subtract the phase
at $z_c$ and divide the difference by $r$. A derivative of order
$j\ge2$ in $Z$ gains $r^{j-1}$. This gives the required finite
higher derivative conditions and a fixed margin of support. The
subtracted phase is retained in the Fourier data. The size $r$
can depend on $i$. Uniformity of the original time interval is
obtained by fixing the smallness of the low-order conditions
first and using the smaller patches for the higher orders.
Take $R$ comparable to $\lambda^{1-2\epsilon_i}$. Finally take
$N$ so large on the failing sequence that the total of the fixed
costs at stage $i$ is at most $N^{\epsilon_i}$. Packet tails may
be taken of any fixed inverse power needed below. This order of
choices leaves $\kappa$ fixed.

\subsection{Density for selected packets}
We spell out the packet convention. Rephase at the ball center
$z_0$ by the factor $e^{i\phi^\lambda(z_0,\xi)}$, where
$\phi^\lambda(z,\xi)=\lambda\phi(z/\lambda,\xi)$. Use a smooth
partition at $R^{-1/2}$-separated slopes up to fixed factors,
with uniformly bounded derivatives in the cap coordinates below.
In the coordinates dual to each cap, localize to translated boxes of
dimensions $1,\sqrt R,\ldots,\sqrt R$. A nonnegative Schwartz
partition can be obtained by taking the squared modulus of the
inverse transform of a bump with small frequency support about
\emph{zero}, normalizing its integral and summing integer translates
in the unit box coordinates. Poisson summation gives the partition
identity. In the notation following (3.9) of \cite{G} the support
box for the Fourier transform of the spatial window must be
centered at zero. Indeed its value there is the integral of the
window. We use a small centered copy of the cap box, so that the
\emph{product} has Fourier support in a fixed enlargement of the
original cap. For example take a sector centered at slope $\sigma$
with $1/2\le\xi_n\le2$ and $|\sqrt R(\xi'-\sigma\xi_n)|_\infty
\le1/32$. In the coordinates $(\sqrt R(\xi'-\sigma\xi_n),\xi_n)$
take the generating bump in the cube of radius $1/256$.
Autocorrelation doubles this radius, so the new slope differs
from $\sigma$ by at most
$R^{-1/2}(1/32+1/128)/(1/2-1/128)<3R^{-1/2}/32$
in each coordinate. Allow fixed margins at the edges of the
annulus and use these boxes up to fixed factors throughout.
Undo the central rephasing.
Let $T$ denote a label, $T^\flat$ its base box, $F_T$ its input
and $U_T$ its output.
The packet is negligible off the corresponding curved plate
inflated by $R^{O(\delta_i)}$, by integration by parts in the
rescaled frequency box. Its central curve solves
\[
 \partial_\xi\phi^\lambda(z,\xi_T)
 -\partial_\xi\phi^\lambda(z_0,\xi_T)=v_T ,
\]
where $v_T$ is the center of $T^\flat$. This is a geodesic in the
original space-time coordinates. Use the entire lattice in the base variables.
A finite sum of band-limited Schwartz windows cannot equal one on
a ball, by real analyticity and decay. We truncate only after
localizing the output.

For $R^{-1/2}\le s\le1$ and a slope cube $\tau$ of radius $s$
centered at $\sigma$, test the labels over $\tau$ with base
boxes in a translate $V$ of $|v'|_\infty\le Rs$,
$|v_n+\sigma\cdot v'|\le Rs^2$.
The density $W$ is the supremum of
\begin{equation}\label{density}
 \left(|V|^{-1}\sum_{\theta_T\subset\tau,\ T^\flat\subset V}
                   \|F_T\|_2^2\right)^{1/2}.
\end{equation}
Here angular containment concerns slopes. We allow fixed
enlargements, in particular the whole box of any single label.
Indeed at scale $s$ a change of slope $O(s)$ shears length $Rs$
by $O(Rs^2)$. Enlarge $s$ by a constant or use comparable adjacent
tests, counting individual boxes at the smallest scale. This
is the normalization of \cite[Definition 4.1]{G}.

\smallskip\noindent
\emph{Tails relative to the density.}
Let $g_\theta$ be the cap input after rephasing and $\eta_j$ the
windows in that frame. Uniform Schwartz decay and the partition
identity give $\sum_j\eta_j^2\ge c>0$ pointwise. Indeed a fixed
number of nearest windows have sum at least $1/2$. Testing
single labels and integrating on any lattice box $D$ therefore gives
\[
 \|g_\theta\|_{L^2(D)}\lesssim R^{(n-1)/4}W .
\]
Consequently $\|\eta_j g_\theta\|_{L^2(D)}$ has the same bound
times $C_A(1+\dist_{\rm box}(D,j))^{-A}$ for every $A$, with
distance measured in unit box coordinates. The output kernel in
these coordinates satisfies the same decay about the translated
gradient, with factor $O(R^{-(n-1)/2})$ by the cap volume.
Indeed after subtracting the linear term all derivatives of the
phase remainder on the fine frequency box are bounded, by
homogeneity and the $O(R)$ bound on frequency derivatives of
the increment. Summation over $D$ gives arbitrarily rapid decay
away from the inflated plate, measured against $W$. In particular
bounded radii give a pointwise bound $C W$ on the ball.

There are $O(R^n)$ labels with centers in a large $CR$ base
ball, by the direction count and the base grid spacings. Omit
the rest by summing the preceding decay. Discard also inactive
plates and labels of norm less than $R^{-B}W$. Each omitted small
label contributes at most $C R^{-B}W$ pointwise by Cauchy--Schwarz.
Choose $B$ large enough for this \emph{initial} error, before
any division by weights. On the retained family, Schwartz errors
can then be taken of any required order by increasing the decay
orders after $B$. We denote a bound $C_A R^{-A}$ of this kind
by $\mathcal E_A$. A nonzero retained weight in \eqref{weights}
is at least $R^{-\Lambda}W^2$, $\Lambda=2B+(n-1)/2$.
Thus polynomial summations and inverse weights after normalization
can be paid for in the choice of $A$. We use $W\lesssim\|F\|_2$
by the forward square sum bound, and often normalize $W=1$.
If $W=0$ the partition identity gives zero input.

\begin{lem}\label{selection}
The density of the input in \eqref{near} is $\ls1$. For a subset of retained
labels $\mathcal I$ write $E_{\mathcal I}^2=\sum_{\mathcal I}\|F_T\|_2^2$.
The synthesized input has squared norm $\ls E_{\mathcal I}^2$,
and its density after analysis at the same scale is
$\ls W(F,B_R)$.
\end{lem}
\begin{proof}
For the first assertion cut the original bounded input to a
translate of the testing box enlarged by
$R^{C\delta_i}(1+C_iN/R)$. The translation removes the frequency
gradient of the central phase, including the phase subtracted in
normalization, evaluated at the center of $\tau$. Across the cap
this gradient varies transversely by $O(C_i Ns)$ and longitudinally
by $O(C_i Ns^2)$. The second estimate follows by differentiating
Euler's identity for a homogeneous phase. On a fine cap the
nonlinear remainder in unit frequency coordinates has derivatives
of fixed order $O_j(C_iN/R)$ after subtracting the linear term.
Thus the part outside the enlarged box is negligible by integration
by parts, with the order chosen after $\delta_i$. On the box
Plancherel and bounded overlap give an upper bound by its volume
times the original squared supremum. Division by $|V|$ proves
the assertion. In particular no supremum bound is assumed for
a general rephased input.

For synthesis, use bounded frequency overlap, and within a cap
retain the $R^{\delta_i}$ dilates of its base boxes. Their point
multiplicity is $O(R^{n\delta_i})$. The discarded tails are
controlled by the preceding box estimate and the norm cutoff.
Write $\mathcal A_U$ for analysis at the label $U$. In
$\mathcal A_U F_T$ the caps must be neighbors. The change between
the two unit box frames is bounded, since the angular difference
is $O(R^{-1/2})$. Outside distance $R^{2\delta_i}$ in that frame,
cutting the original box at $R^{\delta_i}$ and using decay of the
new projection kernel gives an arbitrarily small tail. The remaining
matrix has $O(R^{2n\delta_i})$ entries in each row and column and
uniformly bounded individual operator norms.

For any test in \eqref{density}, all contributing old labels are
in a bounded angular enlargement and an $R^{O(\delta_i)}$ spatial
enlargement. The shear costs at most $Rs R^{-1/2}\le Rs^2$ in the
short direction. Cover by $R^{O(\delta_i)}$ comparable tests, using
individual boxes at the smallest scale. Row and column summation
proves the comparison. Literal monotonicity applies only to the
sum over original labels in \eqref{density}. The comparison just
proved is what allows the use of a theorem on a new input.
\end{proof}

\subsection{Selected inputs and a local quadratic estimate}
For a subfamily $\cT$ let $U_{\cT}=\sum_{T\in\cT} U_T$ and give a
label weight $\omega_T=R^{-(n-1)/2}\|F_T\|_2^2$. Then
\begin{equation}\label{weights}
 \omega_T\ls1,\quad \sum_T\omega_T\ls R^{(n+1)/2}v .
\end{equation}
The first estimate follows by testing a single plate, the second
by Plancherel. All integrals here are in rescaled variables.

\begin{prop}[Metric cone endpoint]\label{metricendpoint}
For each small $\epsilon>0$ and normalized
metric chart operator $\mathcal F^\lambda$ as above, uniformly on
its angular rescalings, one has for $1\le R\le\lambda^{1-\epsilon}$
and annular inputs in the patch
\begin{equation}\label{densityinput}
 \int_{B_R}|\mathcal F^\lambda G_0|^{p_+}
 \le C_\epsilon R^{4/3+\epsilon}
           \|G_0\|_2^2 W(G_0,B_R)^{p_+-2}.
\end{equation}
The density uses the centered windows in \eqref{density}.
The constant depends on the fixed chart and amplitude bounds.
\end{prop}
After taking powers and reducing the loss, the exponents are
those of \cite[Theorem 7.1]{G}. See Section~\ref{direct} for the proof. At fixed radius the square
sum bound makes the density Lipschitz in $L^2$, so smooth
approximation suffices.

Equation \eqref{densityinput} implies the
smooth estimate at $p_+$. Repeat the height decomposition and
cover in \eqref{near} at this exponent. After division by the
upper height the input has density $\ls1$ and squared norm
$\ls R^n v$. Returning to original variables divides the integral
by $N^{n+1+o(1)}$, giving $N^{1/3+o(1)} v$. Restoring heights
and summing costs only logarithms. Thus $s_{p_+}\le 1/(3p_+)=
b_{p_+}$, with no analyticity requirement.

For the normalization at $p_0$ we record
\begin{align}
 \int_{B_R}|U_{\cT}|^{p_+}&\ls R^{4/3}E_\cT^2,\label{endpoint}\\
\int_{B_R}|U_{\cT}|^2&\ls R E_\cT^2,\quad
 \int_Q|U_{\cT}|^2\ls\sqrt R\!\sum_{T\in\cT:\,T\sim Q}\!\|F_T\|_2^2
 +\mathcal E_A W^2 .
 \label{local2}
\end{align}
A zero incidence count gives only a tail estimate. With positive
incidence the cutoff absorbs this error and its counterpart
in \eqref{refined} after taking $A$ sufficiently large.
Here $Q$ has side $\sqrt R$ and $T\sim Q$ means incidence after
a fixed enlargement and packet inflation. Equation \eqref{endpoint}
is \eqref{densityinput} with Lemma~\ref{selection}, since
$(n-1)(p_+/2-1)=4/3$. The other bounds are the fixed-time
$L^2$ theorem for a mixed nondegenerate phase and localization
to active labels, as in \cite[Lemma 3.18]{G}. For example, the
fixed-time bound follows by integrating in space in the Gram
kernel, after cutting to patches on which the mixed derivative
is close to a fixed invertible matrix. The kernel is bounded by
$C_L\lambda^n(1+\lambda|\xi-\xi'|)^{-L}$. On balls meeting
the boundary of $B_R$ we first allow a fixed enlargement in this
and the subsequent estimates. It lies within the normalized chart
and the parameter margin because $R\asymp\lambda^{1-2\epsilon_i}$.

For an arbitrary retained subcollection, let $\mu$ bound the
total incident weight on each fine ball of a union $Y$. Then
\begin{equation}\label{refined}
 \int_Y|U_{\cT}|^q\ls \mu^{2/(n-1)}R E_\cT^2+\mathcal E_A W^q .
\end{equation}
The fine radius and the incident plate enlargement are subpowers
fixed below. We prove this variant of \cite[Theorem A.3]{G} by
keeping the weight inside the decoupling argument.

\subsection{Angular rescaling}
Assign each label once to a global cap $\tau$ of width $K^{-1}$.
For a subfamily in such a cap,
\begin{equation}\label{cap}
 \int_{B_R}|U_{\cT,\tau}|^{p_+}
 \ls K^2(R/K^2)^{4/3}E_{\cT,\tau}^2.
\end{equation}
Put $S=R/K^2$ and $\lambda'=\lambda/K^2$. For slope $\omega$ let
\[
 M\eta=(\eta'/K+\omega\eta_n,\eta_n),\quad
 P(z,\xi)=\phi^\lambda(z,\xi)-\phi^\lambda(z_0,\xi).
\]
Use $u=\partial_\xi P(z,(\omega,1))$ and $t$ as coordinates. Mixed
rank makes this change uniformly invertible on the chart. Set
\[
 Y_x=M^tu=(u'/K,u_n+\omega\cdot u'),\qquad Y_t=(t-t_0)/K^2.
\]
The longitudinal shear is essential. For $\sigma=\omega+\sigma'/K$
and any vector $v$, writing $w=M^tv$ gives
\[
 w_n+\sigma'\cdot w'=v_n+\sigma\cdot v',\qquad w'=v'/K.
\]
A parent test of width $s\le K^{-1}$ is carried to a test
of width $Ks$ at scale $S$, with its center transformed as well.
Test volumes and squared input norms both acquire $K^{-(n-1)}$,
since transformed Fourier data carry $|\det M|$. Restoring output
volume costs $O(K^{n+1})$.

Here are details on uniformity in the change in
\cite[(5.1)--(5.6)]{G}. Homogeneity and Taylor's formula give
\begin{equation}\label{rescaledphase}
 P(z,M\eta)=Y_x\cdot\eta+
 \int_0^1(1-b)\frac{\eta'{}^t P_{\xi'\xi'}
 (z,(\omega\eta_n+b\eta'/K,\eta_n))\eta'}{K^2}\dd b .
\end{equation}
In variables $Y/\lambda'$ the old variables $u/\lambda$ are
linear with coefficients $O(1/K)$ and the old time has derivative
one. The inverse chart in these variables has uniform fixed-order
bounds. Dividing \eqref{rescaledphase} by $\lambda'$ cancels the
denominator in the remainder against the size of the old phase.
Each additional transverse frequency derivative of its Hessian
costs $O(1/K)$. At the central slope the spatial mixed block is
the identity. The time Hessian there is the derivative of the
old transverse Hessian along the ray at fixed $u$, hence is the
curvature form, uniformly definite after choosing sign.

The bounds are uniform under successive
subdivisions. Write $M_{\omega,K}$ for $M$. The product with
$M_{\beta,H}$ is $M_{\omega+\beta/K,KH}$. Subtracting the phase at
a new center cancels the previous subtraction. Differentiating in
the new frequency gives exactly the coordinates for the product
matrix, up to translation. Thus all derivative bounds may be taken
directly from the original chart. At a fixed differentiability
order first normalize the central curvature form and take the
initial output patch and angular aperture small. An initial fixed
angular dilation in \eqref{rescaledphase} makes the higher slope
derivatives of the time derivative small. Spatial derivatives of
the nonlinear term gain the inverse dilation from $u/\lambda$.
The time Hessian stays close to its initial value by continuity.
On a ball of radius $S$, normalizing the phase increment by $S$
gives an additional factor $(S/\lambda')^{j-1}$ for $j\ge2$
output derivatives. These choices give the normalized rank,
curvature and finite derivative margins of \cite[Section 3.2]{G}
and, at a fixed order, \cite[Section 3]{Sch}. Amplitude derivatives
are uniformly bounded by the same chain rule. We keep the
smooth amplitude throughout.

Use two fixed frequency patches with a margin between them.
Keep the amplitude in the inner one. After dilation insert in the
amplitude a slope cutoff supported there and equal to one on
the new cap, choosing a small fixed multiple of $K^{-1}$ for
the original aperture. Its fine support halo is $O(K/\sqrt R)$
after dilation. The cutoffs have values in $[0,1]$. A slope
derivative of order $j>0$ on a factor from $i$ dilations earlier
gains at least $2^{-ij}$ by the product formula. Hence all
Leibniz sums at fixed order are bounded. The radial coordinate
is unchanged. At \emph{every} child, including angular children,
multiply the new data by a smooth outer cutoff equal to one on
the amplitude support. This leaves the output unchanged and
resets the frequency margin after each window convolution.
Use only child balls meeting the current output domain. For
induction starting at $(R_0,\lambda_0)$, the ratio $R/\lambda$
never increases. By the product formula, one step moves the center
in original unit chart coordinates by at most $C R_0/\lambda_0$.
There are $O_\epsilon(1+\log R_0)$ steps, so the total is
$o(1)$ as $R_0\to\infty$ by the parameter margin. This keeps all
descendants inside the fixed extension of the chart. For bounded
starting radii one uses the elementary estimate directly.

\smallskip\noindent
\emph{Comparison at a new center.}
We include time subdivision to identify the cost of changing the
lattice. Write $L=K$, $J=1$ for angular dilation, and $L=1$,
$J>1$, $\omega=0$ for time subdivision, using the old output
coordinates in the latter case. Put $R'=R/L^2$, $S=R'/J$,
$M=M_{\omega,L}$. Child centers $z_c$ in parent coordinates
are within $O(R)$ of $z_0$. For retained labels $\mathcal I$
in the cap (unrestricted for time subdivision) put
\[
 \widehat G(\eta)=\chi(\eta)|\det M|
       \sum_{T\in\mathcal I}\widehat g_T(M\eta),\qquad
 \widehat g_T=e^{i\phi^\lambda(z_0,\cdot)}\widehat F_T ,
\]
with $\chi$ the outer cutoff. The phase is $P(z,M\eta)$.
With $W$ the parent density we claim
\[
 \|G\|_2^2\lesssim R^{C\delta_i}L^{1-n}E_{\mathcal I}^2,
 \qquad W(G,B_S)^2\lesssim R^{C\delta_i}J^{n-1}W^2 .
\]
The first bound is synthesis followed by Plancherel. For the
second, the old boxes now have centers $M^tv_T$, slopes
$\rho_T=L(\sigma_T-\omega)$ and dimensions $\sqrt{R'},1$ in
long and short coordinates. Analysis adds the phase
$\Psi=P(z_c,M\eta)$. Its nonlinear derivatives on the patch are
$O_j(R')$ by \eqref{rescaledphase}. After linear subtraction at
$(\rho_T,1)$ the remainder has bounded derivatives in the old
unit frequency box. So do $\chi$ and the new cap multipliers,
since $S^{-1/2}\ge(R')^{-1/2}$ and the caps must overlap.
Insert a smooth old cap cutoff. Integration by parts and the
box tail estimate thus localize the result at
$M^tv_T-\nabla\Psi(\rho_T,1)$ with the old dimensions, up to
$R^{\delta_i}$ inflation and rapid tails relative to $W$.

Fix a child test $V$ of width $s\ge S^{-1/2}$. Only old slopes
$\rho_T$ in an $O(s)$ neighborhood occur. Split them into
$O(J^{(n-1)/2})$ cubes of width $u=s/\sqrt J\ge(R')^{-1/2}$.
In the frame of each cube center $\beta$, translate $V$ by
$\nabla\Psi(\beta,1)$. The translation error across this cube
is $O(R'u)$ and $O(R'u^2)$, respectively, by Euler's identity.
Reorienting $V$ adds at most $O(Ss^2)$ on the short side. Now
\[
 Ss\le R'u,\quad Ss^2=R'u^2,\quad
 \sqrt{R'}\le R'u,\quad 1+u\sqrt{R'}\le 2R'u^2 .
\]
The last two bounds include the old fine box and its shear.
Thus per cube the relevant old labels are covered by
$O(R^{C\delta_i})$ parent tests of width $u/L$, each of volume
comparable to
\[
 R^n(u/L)^{n+1}= L^{n-1}J^{(n-1)/2} S^n s^{n+1}.
\]
This is uniform in the translation of $V$. Outside these tests
the inflated windows miss after transport. The tails sum even
over all old retained labels and child windows in the test since
both counts are polynomial. Take the \emph{union} of the relevant
labels before synthesis. Apply the forward square sum bound to
their new analysis and the first inequality above to this union.
The volume ratio, number of cubes and determinant give precisely
$J^{n-1}$ after division by $|V|$.

For angular dilation tile the base centers by the $K^{-1}$ tests.
Each group maps to a cube of side $O(S)$ on a base grid of mesh
comparable to $S$. By \eqref{rescaledphase},
$\partial_\eta P(z,M\eta)=Y_x+O(S)$ on the cap and $|Y_t|\lesssim S$.
The inflated fine widths are $o(S)$ for $K\le R^{1/1000}$.
Consequently each group needs only boundedly many radius $S$
balls meeting the transformed domain, with bounded overlap
across groups, up to rapid tails. If \eqref{densityinput} is
available at $S$ with constant $C_*$, the comparison summed over
these balls and groups gives, up to rapid errors,
\[
 \int_{B_R}|U_{\cT,\tau}|^{p_+}
 \lesssim C_* R^{C\delta_i}K^2 S^{4/3+\epsilon}
                   E_{\cT,\tau}^2 W^{p_+-2}.
\]
Here $K^{n+1}K^{1-n}=K^2$ and
$S\le(\lambda')^{1-\epsilon}$ if $R\le\lambda^{1-\epsilon}$.
This implication uses only the smaller radius. After
Section~\ref{direct} it gives \eqref{cap} by taking the losses
to zero independently of the geometric choice of $K$.
By interpolation of integrals with weights $1/4,3/4$ at $2,p_+$,
\begin{equation}\label{sumcaps}
 \sum_\tau\int_{B_R}|U_{\cT,\tau}|^p\ls K^{-1/2}\HH .
\end{equation}
\subsection{Refinement by a decreasing spatial tolerance}
\begin{proof}[Proof of \eqref{refined}]
Let $\beta=q/2-1=2/(n-1)$ and take a small fixed $\nu>0$,
eventually tending to zero. Put $H$ dyadic in $[R^\nu,2R^\nu)$
and $D_j=H^j$ for $0\le j\le J$, where $J$ is maximal with
$D_J\le R^{1/2-4\nu}$. Use a nested grid of slope cubes of width
$1/D_j$ in a fixed unit patch. Assign a label by its central
slope $\sigma_T$, including only the given subcollection. Angular
supports extend into bounded enlargements of these cubes. Put
\begin{align*}
 d_T(z)&=\partial_\xi P(z,(\sigma_T,1))-v_T,\\
 e_T(z)&=|d_T(z)'|/\sqrt R+
             |d_T(z)_n+\sigma_T\cdot d_T(z)'| .
\end{align*}
Here $v_T$ is the base center. For a cube $\tau$ of generation $j$ let
\[
 m_\tau(z)=R^{-B_1}D_j^{-(n-1)}
  +\sum_{T\prec\tau}\omega_T
       \ind_{\{e_T(z)\le (2J+2-j)R^{4\nu}\}} .
\]
The first terms add exactly from children to parent. With parent density normalized to one, take $B_1$
larger than $2B+(n-1)/2$, so every nonzero weight dominates
the auxiliary root term. Restore homogeneity at the end.
Take the incidence enlargement at the root to include
$e_T\le R^{5\nu}$ and use fine balls of radius $H^2$.
Thus $m_{\rm root}\le 2\mu$ on $Y$ whenever there is positive
incidence and $\mu$ is the maximum incident weight. Zero incidence
gives only the packet tails.

At a node use the coordinates of \eqref{rescaledphase} with
$K=D_j$. Cover by output boxes $B$ of radius $H^2$ in these
coordinates and denote by $B^+$ their $R^\nu$ dilates. For
$z,z'\in B^+$ and $T\prec\tau$, the mean value theorem gives
\[
 |e_T(z)-e_T(z')|\le C H^2 R^\nu(1+D_j/\sqrt R)<R^{4\nu}.
\]
Indeed $M^t(d_T(z)-d_T(z'))$ is a difference of transformed phase
gradients at a bounded slope. Its mixed derivatives are bounded.
The formula for $w_n+\sigma'\cdot w'$ above controls the short
component with no loss. Consequently
\begin{equation}\label{budget}
 \sum_{\tau'\text{ child of }\tau}\sup_{B^+}m_{\tau'}
       \le\inf_B m_\tau .
\end{equation}
Every label counted anywhere on the left is available everywhere
on the right. In particular this comparison needs no assumption
on the distribution of incidence inside a box.

Write $U_\tau$ for the sum with labels below $\tau$. Local cone
decoupling on $B$ gives
\[
 \int_B |U_\tau|^q
 \le C_\epsilon H^{q\epsilon}
 \left(\sum_{\tau'}\|U_{\tau'}\|_{L^q(B^+,w_B)}^2\right)^{q/2}
\]
up to a rapid error. Here and in the sum below the measure is
the original output volume, since the node Jacobian is comparable
to a constant which cancels. The cone localization is that proved
in the first exclusion of Lemma~\ref{planes}, with $q$ in place
of $p$. Indeed $H^4R^{2\nu}/(\lambda/D_j^2)\lesssim R^{-2\nu}$
so Taylor expansion on $B^+$ gives the same arbitrary accuracy.
This use of the local cone inequality is independent of the
incidence argument. The weights $w_B$ sum boundedly. The tail
outside $B^+$ is negligible by choosing the decay order after
$B_1,\nu$, using the polynomial bound on each output.

Use H\"older on the sum with weights $a_{\tau'}=\sup_{B^+}m_{\tau'}$,
namely $(\sum x_i^2)^{q/2}\le(\sum a_i)^\beta\sum x_i^q a_i^{-\beta}$.
By \eqref{budget} the first factor is absorbed on dividing by
$(\inf_B m_\tau)^\beta$. In the remaining integrals we may replace
$a_{\tau'}^{-\beta}$ by $m_{\tau'}(z)^{-\beta}$. Set
\[
 I_j=\sum_{\tau}\int_{\Omega_j}|U_\tau|^q m_\tau^{-\beta},
 \qquad \Omega_j=B_{R+jR^{1-4\nu}} .
\]
The original diameter of $B^+$ is at most $CD_j^2H^2R^\nu
\lesssim R^{1-5\nu}$. Summing over boxes meeting $\Omega_j$ gives
$I_j\le C_\epsilon H^{q\epsilon} I_{j+1}$ up to the indicated
errors. The cover and all enlargements fit in the initial chart.

At the last level at most
$C_\nu(1+\sqrt R/D_J)^{n-1}R^{4n\nu}=O_\nu(R^{10n\nu})$
labels at a node meet its tolerance at a point, by counting
directions and then base boxes. The others have rapidly decreasing
output by integration by parts. Cauchy--Schwarz on the retained
terms and the same weighted H\"older inequality give
\[
 I_J\lesssim_\nu R^{10n\nu q/2}
   \sum_T\omega_T^{-\beta}\int_{\Omega_J}|U_T|^q
 \lesssim_\nu R^{10n\nu q/2}R E_\cT^2 .
\]
The last step uses cap volume to give
$\|U_T\|_\infty\lesssim\sqrt{\omega_T}$ and the fixed-time
quadratic bound. Quantitatively, for any $\chi>0$ the loss in
\eqref{refined} can be taken to be $C_\chi R^\chi$ for every
ball in Proposition~\ref{metricendpoint}. Indeed the product
of the decoupling losses is at most
$C_\epsilon^J R^{q\epsilon/2}$. Take the decoupling exponent
and $\nu$ small compared with $\chi$, then $\delta_i\ll\nu$.
The depth is bounded in terms of $\nu$. This proves the uniform
estimate with the same enlarged incidence throughout.
\end{proof}

\subsection{The endpoint for metric cones}\label{direct}
\begin{proof}[Proof of \eqref{densityinput}]
We use two scales of induction as in \cite[Sections 6--9]{G}.
The selection below monitors just one weighted incidence sum.
The transverse restriction estimate replaces the trilinear count.
We use two local facts proved within Lemma~\ref{planes} below, namely
its cone inequality on a single box and the Gram kernel estimate
on a slab. Neither uses \eqref{endpoint} or \eqref{sumcaps}.

Write $P_*=p_+$, $E=\|G_0\|_2$, $W=W(G_0,B_R)$, displaying
the powers of $W$ even when normalized. Induct on radius with constant $C_*$ in the
integral inequality. Use the normalized coordinates of
\eqref{rescaledphase}, also for all descendants. Use
dyadic $K\asymp R^a$, $J\asymp R^b$ locally in this proof,
$0<b\ll a\ll\epsilon$, independently of \eqref{params}.
In estimates below $\lesssim_\circ$ allows $C R^\chi$, with
$\chi$ arbitrarily small \emph{after} $a,b$ are fixed, including
fixed powers of logarithms. This is achieved by choosing the
decoupling losses, $\nu$ in \eqref{refined} and packet inflation
sufficiently small, in that order. Bounded radii follow from
the pointwise estimate after \eqref{density} and $W\lesssim E$.

Keep only labels active on a fixed enlargement of $B_R$, using
the cutoff following \eqref{density}. Then
\[
 \max\omega_T\lesssim W^2,\qquad
 \sum\omega_T\lesssim_\circ R^{(n+1)/2}W^2,\qquad
 \sum\|F_T\|_2^2\lesssim E^2 .
\]
Indeed the active base centers are in a ball of radius $O(R)$,
so use the unit aperture tests. All errors can be made smaller
than $R^{-10}E^2 W^{P_*-2}$ in the final integral by fixing
a large cutoff exponent, then the tail orders. For $W=1$
each retained subfamily has polynomially bounded energy,
independently of $E$, so this convention applies also inside
\eqref{refined} and the local cone inequality.

\smallskip\noindent
\emph{Short time intervals.}
At radius $S=R/J$ and distance $O(R)$ from the parent center
use the comparison in Section~4.4 with $L=1$. The new input of
any selected family has density $\lesssim_\circ J^{(n-1)/2} W$
and squared norm bounded up to the same small losses by the
sum of its old label energies.

Divide time into $O(J)$ intervals of length $R/J$, called strips.
Suppose each label is assigned to at most eight strips, contributing
its full output on each assigned strip. In a strip cover by balls
of radius $S$, retaining on each only active labels. Each label
is retained on boundedly many balls since the central speed is
bounded and the width is $o(S)$. Induction with the preceding
comparison bounds the sum of the integrals up to the allowed
losses by
\[
 C_* S^{4/3+\epsilon}
 J^{(n-1)(P_*-2)/2} E^2W^{P_*-2}
 = C_* J^{-\epsilon} R^{4/3+\epsilon} E^2W^{P_*-2}
\]
so this step pays no power of $K$.

\smallskip\noindent
\emph{A stopping rule.}
Use half-open grids with ordered strips of width $R/J$.
Subdivide into coarse cubes $Q$ of side comparable to $\sqrt R$,
then cells $B$ of side comparable to $K^2$, using dyadic
subdivision relative to the strip width. Use full boxes for
centers and incidence, clipping to $B_R$ only for integration.
Say $T\sim B$ if $e_T\le R^{5\nu}$ somewhere on a fixed
enlargement. Use $H^2\ll K^2$ in \eqref{refined}, so this test
includes incidence on all fine balls meeting $B$. Enlarge the
test for $Q$ to include all its children's tests. Nonincident
terms on the smaller set contribute only rapid tails.

Start with all cells and all active labels on every strip. At
each step there is a set $X$ of cells and a label family
$\mathcal I_i$ on each strip $i$. Track
\[
 I=\sum_{B\in X}\int_B |U_{\mathcal I_{i(B)}}|^{P_*},
 \qquad
 D=\sum_{B\in X}\sum_{T\in\mathcal I_{i(B)},\,T\sim B}\omega_T .
\]
Group the cells by dyadic incident weight $[d,2d)$, $d>0$.
For one such class $X'$ count for every pair $(T,i)$ the cells
of $X'$ in strip $i$ incident to $T\in\mathcal I_i$. Group pairs
by dyadic count $[h,2h)$, $h>0$. Within each count class separate
the labels occurring in at most eight distinct strips of that class
from those occurring in more. Keep \emph{all} pairs of one part,
using the full selected sum on each corresponding strip. Denote
the resulting quantities on $X'$ by $I',D'$.

Some choice satisfies
\[
 I^{1/P_*}\lesssim (1+\log R)^{1+1/P_*}(I')^{1/P_*}
                         +\mathcal E_A W .
\]
Indeed zero weight cells and zero count pairs contribute only
the indicated tails. There are $O(1+\log R)$ positive classes
at each division, by the weight cutoff and the number of cells.
Take the largest integral at the cell division, then apply the
triangle inequality in the direct sum of cell $L^{P_*}$ spaces
at the pair division. If no positive class exists only the error
remains. The few-strip alternative is covered by short time
induction, enlarging its integration sets to the strips.

In the other alternative repeat with these pairs and $X'$ if
$D'<R^{-\xi}D$, $\xi>0$. For large $R$, a positive $D/W^2$
lies between $R^{-\Lambda}$ and $R^{2(n+1)}$, by the cell
count and the total weight bound. Thus at most
$1+\lceil(\Lambda+2(n+1))/\xi\rceil$ steps are needed, so the
total logarithmic loss is a fixed power. Otherwise stop with
\begin{equation}\label{stable}
 d\,\#X'\le D\le R^\xi D'
 \lesssim R^\xi Jh\sum_T\omega_T .
\end{equation}
The last inequality counts fewer than $2h$ incidences per pair
and $O(J)$ pairs per label. Each surviving pair has another
selected pair for the same label at strip index distance at least
three, hence at least $h$ witnesses in $X'$ at distance
$\gtrsim R/J$ in time. The new weight on each cell is at most
$2d$. We use a lower bound only for the old weight on $X'$.

\smallskip\noindent
\emph{Counting through a distant cell.}
On each $Q$ minimize the incident weight left after deleting a
slope ball of radius $C/K$ with arbitrary center, using the
retained family on its strip and membership by central slope.
Write $M_Q$ for the minimum, computed once for the whole cube.
Fix a strip and a class $M_Q\in[M,2M)$, $M>0$. Let $l_0$ be
the largest number of these cubes incident to one label of this
strip. Then
\begin{equation}\label{brush}
 l_0 M h\lesssim_\circ (KJ)^{C_n}\#X'\, W^2 .
\end{equation}
Take a maximizing label as stem. In each of the $l_0$ cubes
delete the ball about its slope, leaving at least $M$ in weight.
For every remaining incident $T$ count with weight $\omega_T$
the triples $(Q,T,B')$ with $B'$ one of its distant witnesses.
This gives the left side even when the incidence in $Q$ takes
place outside $X'$. Fix $B'$ with center $(y,t')$.

Work in units of $R$. Write $x_0(s)$ for the stem and
$v(\sigma)$ for the velocity at the chart ball center, with
$v_0$ that of the stem. The position $F(s,\sigma)$ at $t'$ of
the ray from $x_0(s)$ of slope $\sigma$ satisfies
\[
 F(s,\sigma)=x_0(0)+s v_0+(t'-s)v(\sigma)+O_{C^1}(R/\lambda).
\]
Indeed the velocity field solves
$(D_x\partial_\xi\phi)v=-\partial_t\partial_\xi\phi$.
On the bounded extension it differs from the frozen field by
$O_{C^1}(R/\lambda)$, also in slope. Integrate the flow and its
variational equations. In particular the start-time derivative
is the spatial flow derivative applied to the difference between
the stem and launch velocities. Mixed rank converts incidence
into distance from the ray. At the coarse center time $s$, both
rays are within $O(R^{-1/2+5\nu})$ of the center by bounded
speed. At the witness time the second ray is within this same
distance of $y$, since $K^2\ll\sqrt R$. Flow stability gives
$|F(s,\sigma)-y|\lesssim R^{-1/2+5\nu}$.

For the frozen cone $\tau=f(\xi)$ in spatial frequencies the
velocity is $-\nabla f$. For convex sign use the unit normal
$n_\sigma$ opposite to the corresponding spatial frequency
$\zeta_\sigma=(\alpha_\sigma,1)$. Then
\[
 |\zeta_\sigma| n_\sigma\cdot(v(\sigma)-v(\rho))
 = f(\zeta_\sigma)-\nabla f(\zeta_\rho)\cdot\zeta_\sigma
 \gtrsim|\sigma-\rho|^2
\]
by Euler's identity, definiteness and the bi-Lipschitz slope
change. Reverse the normal for concave sign. Compare candidates
on the same side of $t'$ with $L_j=|t'-s_j|$, $L_1\ge L_2$.
The model difference up to sign is
\[
 A=(L_1-L_2)(v(\sigma_1)-v_0)
              +L_2(v(\sigma_1)-v(\sigma_2)).
\]
Pair with $n_{\sigma_1}$, so both contributions have the same
sign and $|s_1-s_2|\lesssim K^2 |A|$. Subtract the first term
and use $L_2\gtrsim J^{-1}$ and the bi-Lipschitz velocity map
to get
\[
 |s_1-s_2|+|\sigma_1-\sigma_2|\lesssim JK^2 |A| .
\]
The $C^1$ error times this parameter distance can be absorbed
since $JK^2 R/\lambda=o(1)$. A pointwise approximation alone
would not give this step.

The mesh in time and slope is comparable to $R^{-1/2}$, giving
$O((JK^2R^{5\nu})^n)$ choices per side. At each time the stem
meets $O(R^{5n\nu})$ possible coarse cubes. For a fixed slope
the witness determines the base point in original units up to
$O(\sqrt R R^{5\nu}+K^2)$ and $O(R^{5\nu}+K^2)$ in the long
and short coordinates by the formula for $e_T$. The spacings
$\sqrt R,1$ give $O(K^2R^{5n\nu})$ choices. Multiplying these
counts and using $\omega_T\lesssim W^2$ proves \eqref{brush}.

\smallskip\noindent
\emph{Exceptional caps.}
On each strip assign its retained labels once to a fixed grid
of caps at aperture comparable to $K^{-1}$. Take a sufficiently
small fixed multiple of $K^{-1}$ so the rescaled supports fit
in a normalized patch. At each cell exclude caps meeting the
deleted slope ball for $M_Q$. Among incident labels outside
that ball minimize weight left by deleting one further slope
ball of radius $C/K$. Write $\mu_B$ for the minimum. Exclude
also all caps meeting this second ball. Take $C$ larger than
ten times the aperture constant.

There are boundedly many excluded caps per cell. Use the
triangle inequality there for these caps and the remaining sum.
By disjointness of the cells we charge each excluded cap at
most its full integral once per strip. Apply the smaller-radius
implication of Section~4.4 with $S=R/K^2$. The old label energies
sum to at most $CJE^2$ over strips and caps. Thus the excluded
integrals divided by $C_* R^{4/3+\epsilon}E^2 W^{P_*-2}$ cost
at most, up to the allowed losses,
\[
 J K^{2-2(4/3+\epsilon)}=J K^{-2/3-2\epsilon}.
\]
No power of the total number of caps enters this induction term.

\smallskip\noindent
\emph{The other caps.}
Fix a strip, a dyadic class $M_Q\sim M$, a class
$\mu_B\sim\mu>0$ and a surviving output cap $\tau$.
Use the union $Y$ of corresponding cells. A zero minimum leaves
only tails. As the whole cap misses both balls, its incident
weight is at most $2\mu$. Outside the first ball delete a ball
centered on $\tau$ instead of the last minimizing ball. This
leaves at least $\mu$ per cell in plates transverse to $\tau$.
Their union in a cube has weight at most $M_Q<2M$ by nested
incidence. These covering labels may belong to caps excluded
from the output. Multiplying \eqref{brush} by $\mu/h$ and using
$\mu\le2d$ and \eqref{stable}, we obtain
\[
 l_0 M\mu\lesssim_\circ (KJ)^{C_n} R^{\xi+(n+1)/2}W^4 .
\]
Write $I_s=\int_Y|U_\tau|^s$ for this strip's cap output.
By \eqref{refined} and the transverse restriction calculation in
Lemma~\ref{planes},
\[
 I_q\lesssim_\circ R\mu^{2/(n-1)}E^2,\qquad
 I_2\lesssim_\circ K^{C_n}l_0 M\mu^{-1}E^2 .
\]
For the first bound use the finer balls meeting the cells with
the enlarged incidence test. For the second, in each $Q$ take
the union of the cells covered by any one transverse label.
It is contained in that label's single affine slab at $Q$ of
thickness $O(K^2+R^{5\nu})$. This follows by Taylor expansion
of the short coordinate on $Q$ with remainder $O(R/\lambda)$.
Thus each covering label is charged only once per cube. Write
$E_{\tau,Q}^2$ for the energy of all output labels in $\tau$
incident to $Q$. Apply the slab bound to this fixed sum, since
the other terms are rapid tails. Multiplicity and the definition
of $l_0$ give
\[
 \mu I_2\lesssim_\circ K^{C_n}\sum_Q M_Q E_{\tau,Q}^2
 \lesssim K^{C_n}M l_0 E^2 .
\]
Eliminate $l_0 M$ first, giving $\mu^{-2}$ in $I_2$.
Then H\"older with weights $(n-1)/n,1/n$ on $I_q,I_2$
cancels the weight exactly and gives
\[
 I_{2+4/n}\lesssim_\circ
 (KJ)^{C_n}R^{(3n-1)/(2n)+\xi/n}E^2 W^{4/n}.
\]
As suggested in \cite[Section 3.4]{W}, use the global quadratic
bound as well. Giving the last integral weight
$\theta=2n/(3(n-1))\le1$ and $I_2\lesssim_\circ RE^2$ weight
$1-\theta$ gives $P_*$, since
\[
 2+\theta\,4/n=P_*,\qquad
 1+\theta((3n-1)/(2n)-1)=4/3.
\]
In dimension three the weight is one. All estimates here are
for one fixed sum on the whole strip restricted to $Y$.
The remaining sums and triangle inequalities cost only logarithms
and powers of $KJ$ in this last estimate.

Take $\xi<\epsilon/10$, then $0<a<1/1000$ so small that all
powers of $KJ$ here together cost less than $R^{\epsilon/4}$
and $2a+b<\epsilon$, hence $JK^2R/\lambda=o(1)$. Choose
$0<b<a\epsilon/4$, then take the losses implicit in
$\lesssim_\circ$, including the full stopping loss, smaller in
total than $b\epsilon/4$. The two induction terms together cost
less than
half the claimed bound beyond a fixed radius. The last estimate
is independent of $C_*$. This closes the induction.
\end{proof}
\section{Avoiding planes on nested grids}\label{grids}

Use one global grid of $K^{-1}$ caps assigned by central slope,
and a smooth orthonormal frame at each coarse center. In metric
space-time a ray tangent is $(1,v)$ with $|v|=1$. The slope map
is locally bi-Lipschitz onto its image. At fixed slope $v$ varies
by $O_*(R^{-1/2})$ on a coarse cube, with $O_*$ allowing
the losses in $\ls$. Set
\[
 j_*=h_*-1=l+1,\qquad M_0=R^{(l+1)/2-\eta}.
\]
A cube is rich for $\cT$ if for every linear space of dimension
at most $j_*$, deleting the whole caps meeting its $CK^{-2}$
neighborhood in these direction coordinates leaves incident
weight at least $M_0$. One may add boundedly many neighbors
per deleted cap, keeping the same rule throughout.

\begin{lem}\label{planes}
For fixed $\cT$ the total $p$th power on cubes which are not rich
is bounded, up to $N^{o(1)}$, by
\begin{equation}\label{bad}
 \big(K^{-1/(n-1)}+
 K^{200(n+1)^2}R^{-\eta/(n-1)}\big)\HH .
\end{equation}
\end{lem}
\begin{proof}
Choose a witnessing $j$-plane on each such cube. If its
neighborhood meets the direction surface, the plane meets the
slice of time one in an affine $(j-1)$-plane. Indeed a nearby
point has time $1+O(K^{-2})$, so division by that coordinate
moves it by $O(K^{-2})$. Write the affine plane as $w+V$ with
$w\perp V$. For every such $v$ its projection $w+y$ satisfies
\[
 \big||y|^2-(1-|w|^2)\big|\lesssim K^{-2},\qquad y\in V .
\]
This shell lies within $O(K^{-1})$ of a sphere of bounded radius,
possibly a point. Its $K^{-1}$ covering number is
$O(1+K^{j-2})$, counting a zero-dimensional slice separately.
Each covering ball meets $O_*(1)$ caps. The order matters at
tangency. A $K^{-1}$ neighborhood of a tangent line in the
slice would already contain an arc of length comparable to
$K^{-1/2}$.

\smallskip\noindent
\emph{First exclusion.}
On boxes of side $K^2$ use the cone $\ell^2(L^p)$ inequality of
Bourgain and Demeter \cite[Theorem 1.2]{BD}, in dimension $n+1$.
For a set $I$ of caps fixed on the box $D$, the needed localized
form is
\[
 \Big\|\sum_{\tau\in I}U_{\cT,\tau}\Big\|_{L^p(D)}
 \ls \Big(\sum_{\tau\in I}
       \|U_{\cT,\tau}\|_{L^p(w_D)}^2\Big)^{1/2}.
\]
Here $w_D$ decays rapidly off $D$ and the usual negligible tail
is allowed. To justify the cone support, multiply by a Schwartz
cutoff adapted to $D$, bounded below in modulus there, with
Fourier support of radius $cK^{-2}$. Linearize the phase at the
center. The image of the frequency parametrization under the
space-time gradient is the metric light cone. In unit box
coordinates the phase derivatives of order $j\ge2$ are
$O_j(K^{2j}\lambda^{1-j})$. On an $R^{1/100}$ enlargement the
nonlinear phase is $O(K^4R^{2/100}/\lambda)$. Taylor expand the
phase and amplitude to sufficiently high fixed order there, and
then expand the exponential of the nonlinear part. The error is
$O_L(R^{-L})$ for any prescribed $L$ on taking enough terms.
Beyond the enlargement use Schwartz decay, including for the
polynomial terms. Multiplication by a polynomial preserves the
Fourier support of the cutoff. Thus each contribution is within
$O(K^{-2})$ of its conic sector. Apply cone decoupling to the
localized polynomial approximants. Each standard projection
meets $O_*(1)$ of the original sectors and conversely, by mixed
rank and the direction chart. In coordinates of a tangent
plate the projection has a smooth cutoff at unit scale, hence
bounded kernel $L^1$ norm after undoing the dilation. Returning
to the original functions gives the displayed inequality.

For later use the same reduction holds after angular rescaling.
At a point the cone is changed by an invertible linear map on
covectors. In normalized coordinates around a generator the
quadratic equation has the form
$sz=Q(y)+zb\cdot y+c'z^2$ with $Q$ uniformly positive definite.
On $s=1$ the cubic part $Q(y)b\cdot y$ controls $b$ and the
quartic part $Q(y)(b\cdot y)^2+c'Q(y)^2$ then controls $c'$.
The bounded normalized derivatives give a uniformly conditioned
shear of $s$ and normalization of $Q$.

Use disjoint boxes with their outer balls of bounded overlap,
assigning boundary pieces to their parent cube. The excluded caps
are fixed before localization on each piece. Taking the $p$th
power, applying H\"older to the at most $O_*(K^{l-1})$ caps and
using \eqref{sumcaps} costs
\begin{equation}\label{delete}
 K^{(l-1)(p/2-1)-1/2}\HH=K^{-1/(n-1)}\HH
\end{equation}
up to $N^{o(1)}$. The spatial weights sum boundedly for each
global cap. No Fourier projection is applied to an output already
multiplied by a varying selection function.

\smallskip\noindent
\emph{Second exclusion.}
Use fine cells of the radius in \eqref{refined}. Clip each to
its coarse parent for integration, using a full circumscribed
ball $B$ for incidence. These balls have bounded overlap, and
all their incidences are included at the enlarged parent.
After the first exclusion discard at most $A_0$ further caps
on $B$ to minimize the remaining incident weight $\mu_B$.
Choose $A_0$ large enough to cover the fixed large enlargement of
any one cap. The contribution just discarded costs at most a
constant times \eqref{sumcaps}. When $\mu_B=0$ the remaining
output on that cell is negligible.

The positive weights have a polynomial lower bound. Indeed
\eqref{near} and the lower bound on $v$ give $W\ge N^{-C}$
by summing the pointwise packet estimates. Group by dyadic
$\mu_B\sim\mu>0$ and by a surviving output cap $\tau$. Write
$Y$ for the union of the clipped pieces in this group. On
each of their full
balls the entire $\tau$ contribution has incident weight at most
$2\mu$. On the other hand, deleting the neighbors of $\tau$
instead of the minimizing caps leaves weight at least $\mu$.
Consequently there is a cover of multiplicity at least $\mu$
in weight by plates transverse to $\tau$ at angle $\gtrsim K^{-1}$.
These plates need only survive the first exclusion. They are used
as a positive covering measure, independently of which terms are
present in the output. By \eqref{refined},
\begin{equation}\label{largeq}
 \int_Y|U_{\cT,\tau}|^q\ls\mu^{2/(n-1)} R E^2 .
\end{equation}

\smallskip\noindent
\emph{Transverse restriction.}
On $Q$ use only output labels active on $Q$. A covering plate
there lies within $O_*(1)$ of an affine hyperplane $V$ with
normal $\partial_z\phi^\lambda(z_Q,\xi_T)$. Indeed the short-axis
condition and homogeneity give a phase level condition, and
the Taylor remainder is $O(R/\lambda)$. Positivity of curvature
gives a pairing $\gtrsim K^{-2}$ of the unit normal with the
generator of any output direction in $\tau$. Equivalently the
smallest singular value of
$\pi_V\partial_z\partial_\xi\phi^\lambda$ is $\gtrsim K^{-2}$,
where the projection is onto the parallel linear space.
This follows from mixed rank by projecting its range, the tangent
space of the cone, onto $V$.

Here is an explicit allowance for the angle loss. Set $H=\sqrt R$
and cut $\tau$ into at most $O(K^{3n})$ frequency pieces of
diameter $cK^{-3}$. On each piece freeze the direction of the
tangential gradient of a phase difference at the cube center.
Its component in that direction stays
$\gtrsim K^{-2}|\xi-\xi'|$ by the mean value formula and the
$O(H/\lambda)$ variation. In $H$-scaled variables higher tangential
derivatives of order $j$ are bounded by
$C_jH(H/\lambda)^{j-1}|\xi-\xi'|$. Integrating by parts $n+1$
times in the frozen direction bounds the localized Gram kernel by
\[
 CH^n(1+HK^{-4}|\xi-\xi'|)^{-n-1}.
\]
Schur's test costs $CK^{4n}$. Cauchy--Schwarz across frequency
pieces, integration across the thickness and Lemma~\ref{selection}
are covered by $K^{100(n+1)^2}N^{o(1)}$.
For each covering label in $Q$ take the union of all its
assigned pieces. They lie in one slab with the above normal,
allowing the fine ball diameter in its $O_*(1)$ thickness.
Thus the sum of the slab bounds with weights counts each
covering label once per $Q$, with total weight at most $M_0$.
Divide by $\mu$ and sum the local input energies. An output
plate meets $O_*(\sqrt R)$ coarse cubes by bounded speed and
the inflated transverse width. We obtain
\begin{equation}\label{smallq}
 \int_Y |U_{\cT,\tau}|^2
 \ls K^{100(n+1)^2}\frac{M_0}{\mu}\sqrt R\,E^2 .
\end{equation}

\smallskip\noindent
\emph{The intermediate exponent.}
Interpolate the integrals in \eqref{smallq} and \eqref{largeq}
with weights $2/(n+1)$ and $(n-1)/(n+1)$. The power of $\mu$
vanishes and the resulting exponent is $p_b=2+4/(n+1)$.
Interpolate this integral with the global quadratic integral
in \eqref{local2}, giving $p_b$ weight $(n+1)/(2(n-1))$.
The final exponent is $p$ and the power of $M_0/\sqrt R$ is
$1/(n-1)$. In particular
\[
 (M_0/\sqrt R)^{1/(n-1)}=R^{1/4-\eta/(n-1)} .
\]
Summation over $\mu$ takes logarithmically many classes as in
\eqref{refined}. Summing over at most $O_*(K^{n-1})$ output caps
by the triangle inequality still leaves the total $K$ loss below
the second term of \eqref{bad}. Together with \eqref{delete}
this proves the lemma.
\end{proof}

\begin{prop}[Nested families]\label{nested}
There are nonempty nested families $Z_0\supset\cdots\supset Z_{h_*}$
of coarse cubes. Every cube of $Z_0$ has, on its portion in
the original integration domain,
\begin{equation}\label{realmass}
 \int_Q |u|^2\ge N^{-h_*/2-\zeta}v .
\end{equation}
Each cube of $Z_j$ is rich for a family $\cT_j$. For $j>0$ every
label in $\cT_j$ meets at least $R^{1/2-\zeta}$ cubes of $Z_{j-1}$.
\end{prop}
\begin{proof}
Use half-open cubes and integrate on their clipped portions.
Write $U_0$ for the sum of all retained labels. On the parent
ball the initial error $U-U_0$ can be taken smaller than
$N^{-200(n+1)^2}$ by the choice of $B$ after \eqref{density}.
The cost in \eqref{bad} is $o(N^{-pc}\HH)$ by \eqref{params}.
Keep the cubes rich for all retained labels. Double counting
their incidences by \eqref{weights} bounds their number by
\[
 M_0^{-1} O_*(\sqrt R)\sum_T\omega_T
 \ls R^{h_*/2+\eta} v .
\]
Discard those failing \eqref{realmass}. Summing their mass for
$u$ and returning to scaled coordinates costs at most
$O_*(N^{\eta-\zeta}) R^{n+1}v$ in squared norm, since $v\lesssim1$
and the volume conversion is $N^{n+1+o(1)}$. The same holds
for $U_0$ by the initial error and the lower bound on $v$.
Interpolation with \eqref{endpoint} costs
$O_*(N^{(\eta-\zeta)/4})\HH=o(N^{-pc}\HH)$.
Thus $Z_0$ retains \eqref{near} for $U_0$.

Take $\cT_0$ to be the retained family. Given $Z_{j-1}$, let
$\cT_j\subset\cT_{j-1}$ consist of the labels incident to at
least $R^{1/2-\zeta}$ of its cubes. For the difference family
\eqref{local2} costs at most $O_*(R^{1-\zeta})E^2$ there, up to
summable tails, by reversing the sums. With \eqref{endpoint}
this saves $R^{-\zeta/4}$ at $p$. By the
triangle inequality the retained output still has the lower
bound there. Apply Lemma~\ref{planes} to that output and keep the
rich cubes among the preceding cubes. The number of steps is
fixed. All estimates use a bounded enlargement of the original
ball at the outset to accommodate boundary cubes.
\end{proof}

\section{Successive motions along geodesics}\label{motion}

Two estimates in the construction have different roles. The fiber
bound of Lemma~\ref{fiber} makes it possible to freeze the auxiliary
geodesics without losing too many time vectors. The inverse bound
for the resulting map in Section~\ref{freezing} then counts
\emph{distinct} cubes of $Z_0$. Each already carries \eqref{realmass}
for the unsplit output $u$, before any later deletion of labels.

Fix the type $m$ first. The choices in \eqref{params} make
$L_n\zeta<1/(16(m+3))$, where $L_n=10^{6n+6}(n+1)^5$.
This budget covers the losses of rank and multiplicity in
\eqref{contr}. Taylor approximation at error $N^{-1/2}$ costs
only logarithmic degree. Thus with $q=m+3$ the format loss in
\eqref{mass} is $N^{o(1)}$, leaving a saving of $1/(8q)$ in the
power of $N$ before subpower losses.

Use the original analytic chart and metric time. Set
$\delta=N^{-1/2}$. The full coarse boxes have diameter
$O_*(\delta)$ and inner radii $\gs\delta$ before clipping.
Work in fixed larger convex normal patches. Each label has a
single central geodesic extended over the patch. At the time
of an incident center the ray passes within $O_*(\delta)$ by
mixed rank, bounded speed and packet width. In particular any
time bin of length $\delta$ contains only $N^{o(1)}$ such
centers per label, by packing the full boxes.

\begin{lem}[A fiber count]\label{fiber}
Given a point and a direction at a prescribed time, both up to
$\delta N^{8\zeta}$, the total possible packet weight is at most
$N^{1/2+20(n+1)\zeta}$ for all large $N$.
\end{lem}
\begin{proof}
Pull the approximate position and velocity back to time zero
on the unit cosphere, using the fixed sheet. Flow and chart
changes are bi-Lipschitz up to $N^{o(1)}$. This confines the
initial slopes to $O_*(\delta N^{8\zeta})$, leaving at most
$N^{8(n-1)\zeta+o(1)}$ fine directions. At each fixed slope the
initial position is the base center translated by the subtracted
frequency gradient, in the original units and dual frame. This
follows by adding the central gradient back to the ray equation.
Thus no bound on the size of the translation in lattice units
is needed. The spacings are comparable up to subpowers to
$\delta$ in $n-1$ coordinates and $\delta^2$ in the last, giving
$O_*(N^{8n\zeta}\delta^{-1})$ possible centers per slope.
Apply the single-label bound of \eqref{weights}.
\end{proof}

\subsection{Choosing an auxiliary geodesic}
Start at the center $z=(t,x)$ of a cube of $Z_j$, $j\ge1$.
Prescribe a plane of dimension at most $l+1$. Take a surviving
$T\in\cT_j$ at that cube, an incident witness $Q'\in Z_{j-1}$
at time $s_0$, and a label $L\in\cT_{j-1}$ there after excluding
the line of the incoming direction. Direction distances from the
respective forbidden spaces exceed $2N^{-3\kappa}$ in the original
frame, since the tests have thickness $CK^{-2}$ and changes of
frame cost at most subpowers. Variation across a cube is smaller.
Impose $|s_0-t|\ge N^{-2\zeta}$. This costs $O_*(N^{1/2-2\zeta})$
witnesses per label by the time count. Richness at both centers
and Proposition~\ref{nested} bound the sum of $\omega_T\omega_L$
over the remaining triples below by
$M_0^2 R^{1/2-\zeta}/2$, hence by
\begin{equation}\label{triples}
 N^{l+3/2-2\eta-\zeta-o(1)}.
\end{equation}

Fix $L$, with central geodesic $\gamma_L$. Recover the meeting
time $s$ by solving
\begin{equation}\label{meeting}
 F(s,z)=d_g(x,\gamma_L(s))^2-(s-t)^2=0 .
\end{equation}
First replace $x$ and $\gamma_L(s_0)$ by the points on $T$
at $t,s_0$, transporting the velocity of $L$ to the latter
point. The value then vanishes and first variation gives the
derivative $2(s_0-t)(\cos\angle-1)$, where the angle compares
the two forward velocities. Its modulus is
$\gtrsim N^{-2\zeta-6\kappa}$. Restoring the original points
costs $O_*(\delta)$ in both quantities by smoothness of squared
distance. On $|s-s_0|\le\delta N^{4\zeta}$ the derivative keeps
its sign and has modulus at least $2N^{-3\zeta}$ by the bounded
second derivative. Thus the endpoint values have opposite signs.
Each side of $t$ has at most one transverse root, since
$d_g(x,\gamma_L(s))-|s-t|$ is monotone there by unit speed.

For each root, the possible witness centers are within
$O_*(\delta N^{4\zeta})$ of $(s,\gamma_L(s))$, giving at most
$N^{6(n+1)\zeta}$ cubes by packing. At time $t$ the vector
$\exp_x^{-1}(\gamma_L(s))/(s-t)$ approximates the forward
velocity of $T$ within $\delta N^{8\zeta}$. Indeed both endpoints
and the duration change by $O_*(\delta N^{4\zeta})$, and the
inverse exponential has norm equal to the absolute duration
on an exact connection. Division thus costs only $O(N^{2\zeta})$.
Lemma~\ref{fiber} bounds the possible weight of $T$ for each
choice. Dividing \eqref{triples} by these costs gives
\begin{equation}\label{manyL}
 \sum_{\text{possible }L}\omega_L\ge N^{l+1-40(n+1)\zeta},
 \qquad v\gs N^{-40(n+1)\zeta}.
\end{equation}
For the second assertion use $(n+1)/2=l+1$ in \eqref{weights}.
This recovers the size of the initial height layer without a
higher norm assumption on the data.

For each available $L$ fix just one connecting witness and
label $T$. On $T$ take destinations in $Z_{j-1}$ at times
differing from the recovered $s$ by at least $N^{-2\zeta}$.
After rounding to a common $\delta$ grid at least
$N^{1/2-2\zeta}$ distinct times $b$ remain by the same time
count. Keep one destination for each $(L,b)$ at this parent.
Record both signs $\operatorname{sgn}(s-t)$ and
$\operatorname{sgn}(s-b)$. Moving through the meeting reverses
the sign used to invert the chart.

\subsection{The differential of a motion}
In a neighborhood of the chosen point, the coordinates $(s,v,t)$
represent
\[
 z=(t,\exp_{\gamma_L(s)}((t-s)v)),\qquad |v|_g=1 .
\]
Here $v$ is the forward velocity at the meeting, also when the
meeting is in the future. Let $\Psi_L(z,b)$ replace $t$ by $b$
in these coordinates, keeping $(s,v)$ fixed. For either endpoint
$u=t,b$ the inverse uses its own sign. At $u=b$ one has
$|s-b|\ge N^{-2\zeta}/2$ even after rounding. The meeting angle
is unchanged and differs from the witness angle by
$O_*(\delta N^{8\zeta})$. Hence at both endpoints
$|F_s|\ge N^{-3\zeta}$. The first and second derivatives of
the recovered $s$ cost $O(N^{3\zeta})$ and $O(N^{9\zeta})$
by implicit differentiation. Recovering $v$ divides the inverse
exponential by $u-s$. The product rule bounds both chart maps
and their inverses through order two by $N^{30\zeta}$.

In chart variables the differential at fixed $b$ drops just the
$t$ coordinate. Thus its kernel is the connecting ray direction.
For any increment, the norm of its $(s,v)$ part controls its
distance to the kernel up to $N^{30\zeta}$ by the input chart,
and is controlled by its output norm up to the same factor by
the inverse output chart. The least nonzero singular value is
at least $N^{-60\zeta}$. The new column $\partial_b\Psi_L$ has
time component one and all old columns have time component zero.

For use at nearby points we give a complex version of the chart
argument. The squared distance, geodesics and exponential maps
extend holomorphically to fixed neighborhoods on the compact
patches. At a simple root with $|F_s|\ge\sigma$ and first two
derivatives bounded by $C$, the iteration
\[
 s\longmapsto s-F(s,z)/F_s(s_0,z_0)
\]
is a contraction on a disc of radius $c\sigma/C$ if the input
varies by at most $c'\sigma^2/C^2$. Choose the constants to make
the derivative at most $1/2$ and the central displacement less
than half the radius. For $\sigma=N^{-3\zeta}$ one may use
an input ball of radius $N^{-10\zeta}$. On it the root changes
by $O(N^{-7\zeta})$ by contraction, keeping both denominators
separated from zero and the velocities in the analytic patch.
All these estimates have room for a perturbation
$O_*(\delta N^{100h_*\zeta})$ of the initial point.

Start with one cube of $Z_{h_*}$. At each step take as forbidden
plane the image of the differential in the parameters already
chosen, at the actual point of the composed motion. The dimension
is at most $h_*-1=l+1$. Use the selection just proved at the
assigned cube center, identifying nearby tangent spaces by the
fixed frame. Starting at that center, the recovered ray at the
rounded time differs from the destination center by at most
$\delta N^{10\zeta}$ by the velocity estimate and flow stability.
If $e_i$ denotes the discrepancy at step $i$, the chart bounds
give
\[
 e_0=0,\qquad e_{i+1}\le N^{60\zeta}e_i+\delta N^{10\zeta},
 \qquad e_i\le\delta N^{100h_*\zeta}.
\]
Indeed $\delta N^{(100h_*+60)\zeta}=o(N^{-10\zeta-3\kappa})$
by \eqref{params}, so at each step the input stays within the
root ball and the actual kernel direction is within $o(N^{-3\kappa})$
of the chosen direction. The fiber bound was used only at the
assigned center, before propagating this discrepancy.

To bound the least singular value of the composite, first recover
the newest parameter increment by its time coordinate. Subtract
the new column times that increment. On the preceding differential
image, projection perpendicular to the kernel loses at most
$2N^{3\kappa}$, since the excluded plane was that very image.
Inverting on the complement costs $N^{60\zeta}$. The new column
is a unit-speed ray in space-time and is bounded. Thus the inverse
cost grows by at most $N^{80\zeta}$ per step.

Pairwise separation would be insufficient. In flat dimension
five make four moves with all endpoint times zero, with connecting
velocities $v_i$ equal to $e_1,e_2,e_3,(2e_1+2e_2-e_3)/3$.
From the origin each ray meets a line of velocity $e_5$ through
the ray at a fixed positive time. Differentiating
$x+(b-t)v_i(t,x)$ at zero gives the four columns
$(0,v_i-v_{i+1})$ for $i<4$ and $(1,v_4)$. Their rank is three
since $v_4$ is an affine combination of the first three.
Excluding the full preceding image prevents this failure.

\subsection{Freezing the auxiliary geodesics}\label{freezing}
Give each path the product of its auxiliary label weights.
Per parent the total child weight is at least the product of
the first bound in \eqref{manyL} and $N^{1/2-2\zeta}$. Freeze
an ordered sequence of auxiliary labels and pairs of signs.
For that sequence a time vector determines at most one path,
inductively from the root, because the witness and destination
were fixed at each parent. The sum of the sequence weights is
at most $(4\sum_L\omega_L)^{h_*}$ using the original family,
by \eqref{weights} at most $O_*(N^{(l+1)h_*})$. Thus some
fixed sequence gives at least
\[
 N^{h_*/2-50h_*(n+1)\zeta}
\]
different time vectors. Denote the resulting composite by
$B(b_1,\ldots,b_{h_*})$. Each retained vector has a holomorphic
polydisc of radius $N^{-200(h_*+1)\zeta}$ with bounded image.
Indeed a single step, on a half-sized root ball, has complex
derivative at most $N^{60\zeta}$ by Cauchy's estimate and the
bounded chart image. Thus after $i$ steps parameter perturbations
grow by at most $N^{70i\zeta}$, staying inside the next ball.
On the half polydisc the second derivatives of the composite
are bounded by $N^{500(h_*+1)\zeta}$. Its least singular value
at the retained vector is at least $N^{-100(h_*+1)\zeta}$.

Partition parameter space into cubes of side $N^{-1000(h_*+1)\zeta}$
and keep one containing the most vectors. This costs at most
$N^{1100h_*(h_*+1)\zeta}$. Take a retained vector as reference.
The continued real roots stay transverse with unchanged signs
throughout this cube by the same bounds. Successive uniqueness
on the specified input side identifies the other retained
branches with this continuation. The derivative differs there
from its reference value by
less than half the latter's least singular value. Integration on
segments gives a bi-Lipschitz bound with inverse constant at most
$N^{110(h_*+1)\zeta}$. Endpoints assigned to the same terminal
cube are within $O_*(\delta N^{100h_*\zeta})$ of one another.
Their preimages thus lie in a ball of radius at most
$\delta N^{220(h_*+1)\zeta}$. Packing the common $\delta$ grid
bounds their number by $N^{300h_*(h_*+1)\zeta}$.

The combined loss coefficient
$50h_*(n+1)+1400h_*(h_*+1)$ is less than $L_n/4$. Thus
$Z_0$ has at least $N^{h_*/2-L_n\zeta/4}$ distinct terminal cubes.
On the selected closed parameter cube approximate $B$ in the
original analytic coordinates by its Taylor polynomial with
error at most $\delta$. Degree $O_n(\log N)$ suffices since
the cube lies in a fixed smaller fraction of the polydisc.
Take the $C\delta N^{110(h_*+1)\zeta}$ neighborhood of this
polynomial image and intersect with the fixed coordinate box
and time interval of integration. The resulting set $S$ contains
all assigned terminal portions by the discrepancy estimate.
One existential block for the parameters and a squared distance
inequality give format $(1+\log N)^{O_n(1)}$ after elimination.
No union over the selected grid vectors enters this description.
Cover the parameter cube by a $\delta$-grid and use the upper
derivative bound for the true map. The codimension is
$n+1-h_*=l$. Consequently
\begin{equation}\label{contr}
 |S|\le N^{-l/2+L_n\zeta},\qquad
 \iint_S|u|^2\ge N^{-L_n\zeta}.
\end{equation}
Indeed $O(\delta^{-h_*})$ balls of radius
$\delta N^{600(h_*+1)\zeta}$ suffice. For the mass sum
\eqref{realmass} over disjoint terminal portions and apply
\eqref{manyL}, losing at most $L_n/4+1+40(n+1)$ units of
$\zeta$ in the exponent, up to subpowers.

\begin{proof}[Conclusion of Theorem~\ref{anal}]
Apply the localized form of \eqref{mass} with $q=m+3$ to $u$.
All output coordinate changes and central rephasings have been
undone. The height layer has modulus at most one, so its $L^3$
norm is bounded even when $p_0<3$. With $l\ge1$ the upper bound
is $N^{-1/(8q)+o(1)}$. But
\[
 16q L_n\zeta=16\cdot10^{-6n-12}(n+1)^{-11}<1 .
\]
This contradicts \eqref{contr}. Interpolating \eqref{strict} with
unitarity and the smooth $p_+$ bound from \eqref{densityinput} gives
\eqref{interpolate}, allowing an arbitrary small loss at $p_+$.
Lemma~\ref{focus} gives equality there.
\end{proof}

\section{A metric with one-sided compression}\label{metric}

Use horospherical coordinates $(s,z,v)$ in a small hyperbolic
patch, where $z=(u,w)$, $u,v\in\R^k$, and $w$ has dimension
$n-1-2k$. For a function $\alpha$ consider the inverse metric
with quadratic form
\begin{equation}\label{mixed}
 \sigma^2+e^{-2s}\big(|\xi|^2+|\nu|^2+
                 2\epsilon\alpha(s)\xi_u\cdot\nu\big),
\end{equation}
where $(\sigma,\xi,\nu)$ are the dual variables. First use
$\alpha(s)=\exp(-1/s^2)$ for $s<0$ and zero otherwise. Cut off
only the perturbation outside a smaller patch. This is smooth
at zero and is $O_j(\epsilon)$ in every fixed $C^j$ norm relative
to the background. For small positive $\epsilon$ the resulting
metric is positive definite and has sectional curvature
$-1+O(\epsilon)<0$.

At $s=0$ prescribe tangential covector $(\theta,0,0)$ with
$|\theta|\le1/8$ and take the positive normal unit root. Let
$\varphi_\theta$ solve $|d\varphi_\theta|_g=1$ with boundary
value $\theta\cdot u$. Short rays give uniform coordinates
$(\ell,z_0,v_0)$ by signed length and footpoint. Tangential
momenta are conserved while the cutoff equals one. With
$D(\sigma,\theta)=e^{-2\sigma}(1-e^{-2\sigma}|\theta|^2)^{-1/2}$,
the position at height $s$ is
\begin{align}
 Z_\theta&=z_0+(\theta,0)\int_0^s D(\sigma,\theta)\dd\sigma,\notag\\
 V_\theta&=v_0+\epsilon\theta
          \int_0^s\alpha(\sigma)D(\sigma,\theta)\dd\sigma .
 \label{rays}
\end{align}
These equations follow by dividing Hamilton's equations by
$\dot s=(1-e^{-2s}|\theta|^2)^{1/2}$. In a small patch
$0.9\le\dot s\le1$. In particular $V_\theta=v_0$ at $s\ge0$.
On $-3a\le s\le-a/2$ the negative label derivative of $V_\theta$
has least eigenvalue at least $\epsilon(a/4)e^{-16/a^2}$ by
integration over $[-a/2,-a/4]$, where the derivative of
$\theta D$ dominates the identity.

Put $t_0=3a/2$, $r=a/100$, $\delta=L N^{-1/2}$ for a large fixed
$L$. Use packets
\[
 f_\theta=e^{iN\varphi_\theta}
 \chi_1((\ell+t_0)/r)\chi_2(z_0/r)\chi_3(v_0/\delta)
\]
with nonzero smooth cutoffs on unit balls. A grid of mesh
$C_a\delta/\epsilon$ gives $J\asymp_a(\epsilon/\delta)^k$
disjoint initial supports whenever $\delta/\epsilon$ is small.
For $t_0+2r\le t\le t_0+3r$ all transported amplitudes lie in the
same box
\[
 |s|+|z|\le C r,\qquad |v|\le C\delta.
\]
The length along each ray is then between $r$ and $4r$.
All constants are uniform as $\epsilon$ decreases.

\subsection{Spectral localization of the lower bound}
Write $V_0=r^{n-k}\delta^k$. Transport the initial amplitude by
\[
 \left(\partial_t+\nabla_g\varphi_\theta\cdot\nabla_g+
                 \tfrac12\Delta_g\varphi_\theta\right)A=0 .
\]
Here the gradient pairing is the metric pairing. The approximate
wave $w=e^{iN(\varphi_\theta-t)}A$ has conserved squared norm
comparable to $V_0$. Its amplitude derivatives of order $j\le2$
have $L^2$ norm at most $C_a\delta^{-j}V_0^{1/2}$. The eikonal
and transport equations cancel the $N^2$ and $N$ terms, giving
\begin{align*}
 \|(\partial_t^2+\Pe^2)w\|_2&\lesssim_a\delta^{-2}V_0^{1/2},\\
 \|(\Pe^2-N^2)w\|_2&\lesssim_a(N/\delta+\delta^{-2})V_0^{1/2}.
\end{align*}
The scalar bounds
$|1-\psi(\lambda/N)|\lesssim|\lambda^2-N^2|/N^2$ and
$|\lambda-N|\le|\lambda^2-N^2|/N$ control the cutoff error and
the initial velocity mismatch. Compare $\psi(\Pe/N)w$ with
$U_N f_\theta$ using Duhamel on the annulus, where the sine
propagator divided by $\Pe$ costs at most $2/N$. Thus the relative
$L^2$ error in the true wave is bounded by
\[
 C_a\big((N\delta)^{-1}+(N\delta)^{-2}+L^{-2}\big).
\]
Choose $L$ first and then $N$ so that less than half the norm is
lost. The true output of each packet has squared mass
$\gtrsim_a r V_0$ in the common space-time box. Independent random
signs remove cross terms in expectation. One choice gives total
squared mass at least $c_a r J V_0$. H\"older on a box of volume
$O(rV_0)$ and the disjoint input supports give a norm ratio
$\gtrsim_a r^{1/p}J^{d_p}$.

This proves the lower bounds in Theorem~\ref{counter}, both for
fixed $\epsilon$ and for $\epsilon=c_0N^{-\gamma}$ with
$0\le\gamma<1/2$. At fixed $\epsilon$ the same construction
contradicts \eqref{mass} for the smooth metric since $JV_0$
stays positive uniformly, the input stays bounded and the boxes
have bounded format with volume tending to zero. The upper bound for \eqref{smoothline}
follows from the smooth bound at $p_+$, interpolating with
$L^2$ below it and the fixed-time $L^\infty$ bound above. Lemma~\ref{focus}
supplies the other lower bound.

\subsection{Analytic approximation in exponent}
To retain an analytic metric globally one cannot cut off an
analytic germ. Fix an integer $j\ge2$ and prescribe the
$(j+1)$-jet of the perturbation tensor of \eqref{mixed} with
$\alpha(s)=s^{j-1}$ at the origin. There is a global analytic
symmetric contravariant tensor $H$ with this jet. Indeed take
the connection Laplacian on the tensor bundle for $g_0$. Its
eigensections are analytic by analytic elliptic regularity.
Finite spectral sums of a smooth section converge in $C^{j+1}$
by elliptic estimates and Sobolev embedding. The smooth jet map
is onto by a polynomial and cutoff construction. Its restriction
to finite sums has dense linear image in a finite-dimensional
space and is therefore onto. Take $g^{-1}=g_0^{-1}+\epsilon H$.

Use a variable radius $r_1$ for the jet comparison. On a ball
of radius $Cr_1$, with position and length scaled by $r_1$,
the difference from the model and its first two scaled
derivatives are $O_j(\epsilon r_1^{j+2})$.
The initial normal root has the same accuracy. Gronwall applied
to the equations and to their first variations shows that
\eqref{rays} has error $O_j(\epsilon r_1^{j+3})$ in position,
also after differentiating in $\theta$ or scaled footpoints.
Changing from length to height uses the positive lower bound for
$\dot s$. For incoming heights $s<0$, $|s|\asymp a$, take
$r_1=a$, independently of the smaller observation length. Solve
$Z_\theta=z$ for $z_0$, possible since its footpoint derivative is
$I+O_j(\epsilon a^{j+2})$. The extra derivative in $V_\theta$
from this inversion is $O_j(\epsilon a^{j+3})$ since
$\partial_\theta z_0=O(a)$. At $v_0=0$ the
resulting $V_\theta$ has label derivative
\[
 \epsilon\frac{s^j}{j}
 \big(D(0,\theta)I+\theta\otimes\partial_\theta D(0,\theta)
                                      +O_j(a)\big).
\]
The symmetric main term is bounded below by $I$. Integration
along a label segment gives separation $\gtrsim_{a,j}\epsilon
|\theta-\theta'|$. Varying $v_0$ by $O(\delta)$ changes the
position by $O(\delta)$. This ensures disjoint incoming packets
as above.

At fixed $\epsilon$ take $r_1=r=c_a(\delta/\epsilon)^{1/j}$
for the outgoing comparison.
The outgoing box has transverse width $O(\delta+\epsilon r^j)$.
The amplitude calculation remains valid since $r\gtrsim\delta$,
and the integrated error is uniform relative to the length $r$
of the observation interval. Consequently
\begin{equation}\label{approach}
 s_p(g)\ge kd_p/2-1/(2jp).
\end{equation}
First choose $j$, then $\epsilon$ to enter the prescribed
neighborhood, and only then let $N$ tend to infinity. This proves
the analytic supremum assertion. In dimension three,
\eqref{approach} and
Theorem~\ref{anal} require
$m+3\ge 6j\,10^{-60}/(100\cdot4^{21})$ for these examples.
More generally a sequence with $s_3\to1/12$ admits no uniform
type. Uniform exponents do not require uniform bounds for the
constants in \eqref{sublevel}.

\section{The transition near constant curvature}\label{perturb}

In a polar chart for $g_0$ centered at the origin put
$x=2\tanh(r/2)\omega$ and
\[
 (T,X)=\frac{2(\sinh t,\sinh r\,\omega)}{\cosh t+\cosh r},
 \qquad \Omega=\frac2{\cosh t+\cosh r}.
\]
The identities $T\pm|X|=2\tanh((t\pm r)/2)$ imply
\[
 -dT^2+|dX|^2=\Omega^2(-dt^2+dr^2+\sinh^2 r\,d\omega^2).
\]
The map is smooth at the center, with $X=x,T=0$ initially.
Thus $X\cdot\xi\pm T|\xi|$ solve the two eikonal equations.
In \eqref{fio} for $g_0$ expand the amplitude in a Fourier series
in the normalized frequency after inserting a larger cutoff.
The coefficients have summable supremum norms, and the Fourier
modes translate the input by multiples of $h$. The annular
estimate in \cite[(7.3)]{O} gives
\begin{equation}\label{flat}
 A_p(g_0,N,a)\lesssim N^{\max(0,b_p)}
       \Lambda^{\min((n-1)(1-2/p),\,2/p)} .
\end{equation}
At $p_0$ it gives the same bound on a fixed short interval starting
at zero. Indeed on $|T|\asymp b\gtrsim h$ the cost is
$Cb^{1/p_0}\log(2+b/h)^{2/p_0}$ by dilation, and on $|T|\lesssim h$
one uses an integrable kernel. This argument also gives a bound
with the time weight $\la T\ra^{-6}$ on the whole line, since
the weighted dyadic sum converges at infinity. The change of
variables has bounded Jacobian and inverse on the patches.
The lower-order terms of the wave operator have been accounted
for in the amplitudes of Section~\ref{param}.

For a varying metric let $\epsilon=h^\gamma$, reducing to
$\gamma\le1$ if necessary. By differentiating the Hamilton equations
and using Gronwall and the inverse function theorem, the phases
in these coordinates differ from the hyperbolic phases by
$O(\epsilon)$ in $C^{100(n+1)-2}$ on the unit annulus. For example
the spatial projection and its inverse have these bounds for the
difference, and the action integral along the rays has the same
bounds by the chain rule. After taking out the amplitude as above
we need only consider on a fixed compact set the integral
\begin{equation}\label{pert}
 \int e^{i(X\cdot\xi-T|\xi|+Q(Y,\xi))}\widehat f(\xi)\dd\xi,
 \quad Y=(T,X),\quad |\xi|\sim h^{-1}.
\end{equation}
The sign of time may be reversed. Extend $Q$ by a fixed cutoff
in $Y$ and homogeneity in $\xi$. Its stated derivative bounds
on the unit annulus are unchanged up to constants. We work on a
small cap and at $p=p_0$ until the last interpolation.

\begin{lem}[Translated averages]\label{translated}
Let $h\le w\le1$. For a finite set of directions $\omega$ in a
small cap let $A_\omega$ be the normalized indicator of a box
of half-length $h$ along $\omega$ and transverse radius $w$.
Suppose $|D_\omega|\le Cw$ and
$|D_\omega-D_{\omega'}|\le Cw|\omega-\omega'|$. Then
\[
 \|\sup_\omega |(A_\omega*f)(\cdot+D_\omega)|\|_n
 \lesssim(1+\log(w/h))^{2/n}\|f\|_n .
\]
\end{lem}
\begin{proof}
Scale to $w=1$ and set $\delta=h/w$. Let $U$ be the supremum
of the unshifted maximal $L^2$ norms for thicknesses
$\delta\le d\le1$ for this finite direction set. Linearize at
$\omega(x)$, obtaining $T$. For directions at $x,y$ separated
by $\alpha$, the kernel of $TT^*$ is at most $C/(d+\alpha)$.
Indeed in the span of the normals the two widths of the intersection
are bounded by $Cd$ and $C\min(1,d/\alpha)$, and normalization
costs $d^{-2}$. Intersection implies
\[
 |x-y|\le C,\qquad |(x-y)\cdot\omega(x)|\le C(d+\alpha).
\]
The second inequality uses the Lipschitz bound on the translations.
Split by $d+\alpha\sim2^j d$. Each term is dominated by a fixed
dilate of an unshifted average of thickness $2^jd$ centered at
$x$, or a ball average at the last scale. A common dilation leaves
the maximal norm unchanged. Thus
$\|T\|_2^2\lesssim(1+\log(1/\delta))(1+U)$.
First take the supremum for zero translations and solve for $U$.
Then insert this bound for the translated family. Interpolation
with $L^\infty$ proves the result.
\end{proof}

For kernels dominated by sums of the corresponding translated
averages on common $2^j$ dilates with coefficients $O(2^{-2j})$
one obtains
\begin{equation}\label{vector}
 \left\|\Big(\sum |K_\omega*f_\omega|^2\Big)^{1/2}\right\|_p
 \lesssim\Lambda^{1/n}
 \left\|\Big(\sum |f_\omega|^2\Big)^{1/2}\right\|_p .
\end{equation}
Indeed use Cauchy--Schwarz in each average, pair the squared sum
against a unit $L^{(p/2)'}=L^n$ function and move the reflected
averages to that function. Lemma~\ref{translated} applies also to
the reversed shifts. The estimate persists with the same weight
$\la(Y-z)/L\ra^{-M/p}$ on both sides when $L\gtrsim w$, provided
the kernel decay is increased by $M+2$ orders, since the ratio of
weights costs $O(2^{jM/p})$.

\subsection{Freezing and angular subdivision}
Use nested half-open dyadic cubes of side $r$ in the slope variables
$\xi_i/\xi_n$, $\xi_n>0$. Let $F_{z,\theta}$ be \eqref{pert}
restricted to such a cube with $Q(Y,\xi)$ replaced by $Q(z,\xi)$.
With $M=10(n+1)$ put
\[
 H_L(Y)=L^{-n-1}\la Y/L\ra^{-M},\qquad m_0(z)=\la z_T\ra^{-6},
\]
\[
 E(L,r)^p=\int m_0(z)\int H_L(Y-z)
 \Big(\sum_{\theta:\,\text{side }r}|F_{z,\theta}(Y)|^2\Big)^{p/2}
 \dd Y\dd z .
\]
Let $E^0$ denote the expression for $Q=0$. For $h\le L\le1$
let $r_L$ be the next dyadic size at or above $\sqrt{h/L}$.
We claim
\begin{align}
 E(L,r)&\lesssim\Lambda^{5/p}E(L,r_L)\qquad(r\ge r_L),\label{angular}\\
 E(L,r_L)&\lesssim\Lambda^{1/n}E(L',r_L)
 \quad(L\le L'\le1,\ \epsilon L'\lesssim\sqrt{hL}).\label{freeze}
\end{align}

For \eqref{angular} multiply each child wave by
$\eta((Y-z)/L-v)$, with $\eta$ Schwartz, bounded away from zero
in modulus on the unit ball, and with sufficiently small compact
Fourier support about zero. At unit frequency the thickness is
$O(h/L)$, and angular enlargement is $O(h/L)$. The precise extra
input to this argument is \cite[Theorem 1 and Corollary 17]{Tem}
in dimension $n+1$, with sector thickness comparable to $h/L$,
exponent $p_0$ and loss $(\log(2+L/h))^{5/p_0}$. It uses the
critical annular and auxiliary current and energy inputs 4--7
there. The Hilbert
coordinates are the parents, a child occupying only the coordinate
of its parent. Thus the sum in a coordinate is exactly the
localized parent. For the angular indexing one must keep distinct
children distinct. Assign each child center to its nearest point
of a maximal separated net. At most a bounded number map to a
single point. Use that many colors to make the assignment injective
on each color, apply the estimate and use the triangle inequality.
The fixed enlarged sectors allowed there contain the resulting
supports. When $L/h$ is
bounded one may simply use the finite sum. Integrating the $p$th
power against $\la v\ra^{-M}\dd v$ gives the displayed weight,
since its convolution with $|\eta|^p$ is comparable to itself.
Integrate next in $z$. This step uses a logarithmic reverse square
function, stronger than the scalar annular input alone.

For \eqref{freeze} fix $|z-z'|\le L'$ and put $w=h/r_L\asymp
\sqrt{hL}$. The change from $F_{z',\theta}$ to $F_{z,\theta}$
is the multiplier with phase $D=Q(z,\cdot)-Q(z',\cdot)$.
Its derivatives on the unit annulus are bounded by $Cw$.
At the central direction $\omega$ the translations
$D_\omega=\nabla D(\omega)$ obey Lemma~\ref{translated}.
In the coordinates $\xi=h^{-1}(\rho\omega+r_L\zeta)$,
$\zeta\perp\omega$, $\rho\sim1$, the remainder after removing
$D_\omega\cdot\xi$ has the requisite derivatives bounded by
$Cwr_L^2/h\lesssim1$. This follows from homogeneity in the radial
variable and the transverse Taylor remainder. Insert a smooth
enlarged cutoff equal to one on the hard cap, and integrate by
parts $4M$ times. The kernel is bounded by a rapidly decreasing
function of the translated coordinates at widths $h,w$ with
normalization $(hw^{n-1})^{-1}$. Apply \eqref{vector}, average
$z'$ over $B(z,L')$, and interchange the integrals. Use
$m_0(z)\asymp m_0(z')$ and
\[
 (L')^{-n-1}\int_{|z-z'|\le L'}H_L(Y-z)\dd z
 \lesssim H_{L'}(Y-z').
\]
For $|Y-z'|\le2L'$ use total mass and outside use
$L^{M-n-1}\le(L')^{M-n-1}$. This proves \eqref{freeze}.
When $\epsilon\lesssim w$ one can instead compare with $Q=0$
directly at cost $\Lambda^{1/n}$.

Start at $L_0=h/\epsilon$. For $|Y-z|\le c L_0$ the difference
of the original and frozen phases has bounded derivatives in
$h\xi$. Its spatial kernel is dominated at the output point by
$Ch^{-n}\la X/h\ra^{-4M}$. Average over such $z$, using Jensen
and $h\le L_0$, to bound the desired norm by $CE(L_0,1)$.
At the other end, after integrating $z$ in $E^0$ the time weight
is at most $C\la T\ra^{-6}$. Apply the planar angular projection
estimate \cite[Theorem J, (5.3)]{ADHPR} at fixed time in each
coordinate pair $(X_i,X_n)$. The hard slope intervals are angular
intervals in these planes. Their products give exactly the hard
slope cubes. Fubini and random signs in earlier square sums,
using the scalar and Hilbert space Khintchine inequalities, give
the iterated bound with a fixed power of $\Lambda$ since $p<4$.
The weighted Euclidean estimate following \eqref{flat} now gives
$E^0(L,r_L)\lesssim\Lambda^{C_n}\|f\|_p$.

From $L_j$ apply \eqref{angular}. If $\sqrt{hL_j}\gtrsim\epsilon$,
compare to zero phase. Otherwise apply \eqref{freeze} with
$L_{j+1}=\min(1,\sqrt{hL_j}/\epsilon)$. Before truncation, writing
$L_j=h^{a_j}$ gives
\[
 a_{j+1}=a_j/2-(\gamma-1/2),\qquad
 a_j=\gamma2^{-j}-(2\gamma-1).
\]
There are boundedly many steps when $\gamma>1/2$.
At $\gamma=1/2$ it takes $O(1+\log\Lambda)$ steps to reach
$L_j\ge e^{-1}$, which suffices for direct comparison. Each
step costs at most $C\Lambda^{5/p+1/n}$. This proves
\eqref{phasebound} at $p_0$. Interpolate with unitarity below
$p_0$. Above it use the $L^\infty$ cost $O(N^{(n-1)/2})$ obtained
by subdividing into $\sqrt h$ caps, each with an integrable
translated kernel by the same Taylor calculation. The power is
$(n-1)(1-p_0/p)/2=b_p$. This completes Theorem~\ref{counter}.

\section{An even-dimensional interpolation}\label{evproof}

Here is the scalar interpolation behind Theorem~\ref{even}.
At $r=2+8/(3n+2)$ the single-branch estimate of Schippa
\cite[Theorem 9.1 and Proposition 9.2, (101)]{Sch} gives
$s_r\le nd_r-1/r=(n-2)d_r/4$, since the two spatial dilations
cancel and time contributes $N^{-1/r}$. Interpolate with unitarity.
At $p_*$ below, interpolate the scalar consequence of
\cite[Theorem 2.3]{W} for $t>p_*$ with $L^2$ and let $t\downarrow p_*$
in $s_{p_*}\le d_{p_*}b_t/d_t$. The chord from $r$ to $p_*$
exceeds the focusing line at $p_+$ by
\[
 \frac{d_{p_*}-d_{p_+}}{d_{p_*}-d_r}
 \left(\frac{n-2}4d_r-b_r\right)=\frac{2}{(n+2)(3n+2)}.
\]
We give the argument with the additional density factor.

Take even $n\ge4$, $k_b=n/2+2$, $d=n+1+k_b$, and
$r=2d/(d-2)=2+8/(3n+2)$. We prove the ball estimate
\begin{equation}\label{evenball}
 \|U\|_{L^r(B_R)}
 \lesssim_\epsilon R^{\alpha+\epsilon}
     E^{2/r} W^{1-2/r},\quad
 \alpha=nd_r=1/r+(n-2)d_r/4,
\end{equation}
where the density uses the full lattice. The argument uses a single
broad decomposition at each radius. Use the same packet
normalization as in Section~\ref{wavepackets}.

First keep only plates meeting a fixed enlargement of the ball.
Their squared input energy $E_a^2$ is bounded by $CE^2$ and by
$CR^{n+O(\delta_i)}W^2$, the latter by the $s=1$ tests covering
the active base boxes. Indeed the variation of the phase gradient
across the ball at any fixed direction is $O(R)$. The rapidly
decreasing tail is measured against the density as above.
Apply Schippa's broad estimate \cite[Theorem 1.2]{Sch} in
space-time dimension $n+1$ with parameter $k_b$. Localize at
radius $R$ by subtracting the central phase and dividing its
increment by $R$ in coordinates $z_0+RZ$. The higher derivatives
gain powers of $R/\lambda\le1$. The broad contribution on the
$K^2$ balls, including summation over the nonexceptional caps,
is bounded by
\[
 K^{C_{\epsilon'}}R^{\epsilon'} E_a
 \lesssim K^{C_{\epsilon'}} R^{\epsilon'+O(\delta_i)+nd_r}
       E^{2/r}W^{1-2/r}.
\]
Here one uses the same active input before the broad partition.
For smooth cap cutoffs the squared input sum is controlled by
bounded overlap and the density by Lemma~\ref{selection}.

On each small ball the exceptional caps meet the $K^{-2}$
neighborhoods of a bounded number of $(k_b-1)$-planes. There
are $O(K^{k_b-3})$ such caps by the argument of
Lemma~\ref{planes}. Apply its localized cone inequality at $r$
and use H\"older for the cap sum. After summation of ball weights
apply the change of variables preceding \eqref{sumcaps} and
induct at $R'=R/K^2$ and $\lambda'=\lambda/K^2$. The net norm
factor is
\[
 K^{(k_b-3)d_r+2/r-2(\alpha+\epsilon)+\epsilon'}
 R^{O(\delta_i)}
 =K^{-2\epsilon+\epsilon'} R^{O(\delta_i)} .
\]
In this induction use the same original chart for all descendants,
as in \eqref{rescaledphase}. The density comparison there applies
with $W$ in place of $1$. A smooth angular projection is
uniformly bounded in the fine cap coordinates and has the same
Schwartz kernel bounds. Each old packet meets boundedly many
such projections. The localized cone inequality may be used with
weights on a fixed multiple of the parent ball because $K^2\ll R$
makes the Schwartz tail beyond that multiple smaller than any
fixed negative power of $R$. Fixed multiples in the rescaled balls are
covered by boundedly many balls of the induction size.

Choose $\epsilon'\ll\epsilon$, then $K\asymp R^\nu$ with
$\nu C_{\epsilon'}<\epsilon/4$, $\nu<1/1000$, and finally the
inflation exponent so small that the displayed $O(\delta_i)$
is below $\nu\epsilon/4$. The broad estimate has spare power
and the induction coefficient in the narrow estimate is less
than $1/2$ beyond a fixed radius. Bounded radii use the elementary
kernel bound after \eqref{density}. This proves
\eqref{evenball} by induction on the radius, uniformly for
$R\le\lambda^{1-\epsilon}$ in the normalized class. Only the
coordinate and density comparisons have been used from the angular
rescaling argument. The induction supplies the ball estimate here
without \eqref{densityinput}.

Cover at $R=\lambda^{1-o(1)}$ as in \eqref{near}, decompose the
input into bounded height layers and restore the original
variables. The power in the operator norm is
$\alpha-1/r=(n-2)d_r/4$. Interpolation with $L^2$ proves
\eqref{low}, sharp over the indicated metrics by
Section~\ref{metric}. Wang \cite[Theorem 2.3]{W} gives the focusing
line at the limiting exponent
\[
 p_* = 2+\frac8{3n-2-4/(n+1)}.
\]
To keep track of the centered density at $p_*$, run Section~\ref{direct} at $P_*=p_*$,
with radius exponent $A=(n-1)(p_*/2-1)>1$ in place of $4/3$.
The two induction factors become $J^{-\epsilon}$ and
$J K^{2-2(A+\epsilon)}$. The remaining cell estimate at $2+4/n$
is unchanged. Interpolate it with \eqref{evenball} at $r$ applied
to the same strip and cap, using Lemma~\ref{selection} and
taking the loss in \eqref{evenball} smaller than $\epsilon/10$.
With $w=8n/(3n^2+n-6)$ one has
\[
 w(2+4/n)+(1-w)r=p_*,\qquad
 w(3n-1)/(2n)+(1-w)n(r/2-1)=A.
\]
Thus the same induction closes. All ingredients of that section
prior to its last interpolation are independent of parity,
including the weighted argument at $q$. Normalization and height
decomposition as above now give $s_{p_*}\le b_{p_*}$.
Interpolating in $1/p$ between $r$ and $p_*$ gives
\eqref{evhigh}. In four dimensions the points are
$(r,s_r)=(18/7,1/18)$ and $(p_*,b_{p_*})=(66/23,7/66)$,
where the first ordinate denotes the upper bound.

\subsection{A limitation of the scalar bounds}
To use the argument of Section~\ref{grids} with threshold $R^x$
at $p=p_+$, elimination of $\mu$ and interpolation with the
quadratic bound give a power $(x-1/2)(p-2)/2$ relative to $RE^2$.
Equating this to $p$ times the right side of \eqref{evhigh} gives
\[
 x=\frac n4+\frac1{n+2},\qquad
 \frac{n+1}4-x=\frac{n-2}{4(n+2)} .
\]
The proportion of auxiliary labels guaranteed by the count is
now only of order $R^{2x-(n+1)/2}$. In particular the power cost
does not disappear as $\kappa\to0$.

For another check normalize the energy to $R^{n/2}$ and put
$\mu=R^u$, $u=n(n+1)/(4(n+2))$. The three norm exponents in
the refined, broad and transverse estimates with incidence
bound $R^{(n+1)/2}$ are respectively
\[
 (n-1)/2+u/(n+1),\qquad n/2,\qquad n/2+(n+1)/4-u .
\]
They are collinear at reciprocal exponents $1/q,1/r,1/2$,
where $q=2(n+1)/(n-1)$. For $n=4$ a scalar function of height
$R^{13/24}$ on volume $R^{15/4}$ has precisely these norm powers
$5/3,2,29/12$. At $14/5$ its norm power is $79/42$, giving
$2/21$ after subtracting $5/p$. Its square mass is only a
fraction $R^{-1/6}$ of the global budget. This example tests the scalar interpolation constraints alone.

\section{Nonlinear solution maps in three dimensions}\label{nonlinear}

Write
\[
 W(t)(f,g_1)=\cos(t\Pe)f+\frac{\sin(t\Pe)}{\Pe}g_1 ,
\]
using the continuous value at zero. We first work on a fixed
short interval $[0,T_0]$. On a dyadic annulus of frequency $N$
the $L^3_{t,x}$ estimate for $W$ has data cost
\[
 L_g(N)(\|f_N\|_3+N^{-1}\|g_{1,N}\|_3).
\]
The choices of $L_g(N)$ are $C\Lambda^{2/3}$ on the
hyperbolic metric, $C N^{1/12-c_3(m)}$ on an analytic metric, and $C_\epsilon N^{1/12+\epsilon}$
on a smooth metric. These follow from \eqref{flat},
\eqref{strict} and the smooth estimate from \eqref{densityinput}
by the multiplier bound \eqref{kernel}. Symmetry gives negative times.

\subsection{Two linear estimates}
For $w=W(t)(f_N,g_{1,N})$ the same bound with a further factor
$N$ holds for $\partial_t w$. Divide the full interval into
intervals $J$ of length comparable to $N^{-1}$. The fundamental
theorem of calculus gives
\[
 \sup_J\|w(t)\|_3\le C\big(N^{1/3}\|w\|_{L^3(J\times M)}
          +N^{-2/3}\|\partial_t w\|_{L^3(J\times M)}\big).
\]
Bound each right side by the corresponding full-interval norms,
take the supremum and interpolate in time. Passage from $L^3_t$
to $L^d_t$ costs $N^{1/3-1/d}$. Thus the two components of $X_d$
have the same cost $N^\sigma L_g(N)$ in the displacement.
For recombination, insert enlarged spectral cutoffs. The random
signed sums of these smooth dyadic multipliers are uniformly
bounded on $L^3$ since the symbol at each nonzero spectral parameter
has bounded overlap and uniform order-zero derivative bounds.
Equivalently one sums the off-diagonal kernel and its first
derivatives from \eqref{kernel} and uses the $L^2$ bound in the
Calder\'on--Zygmund theorem. Duality and Khintchine give square
function recombination. Minkowski moves $\ell^2$ outside each
of the space and time norms, whose exponents are at least two.
Consequently
\begin{equation}\label{freeX}
 \|W(\cdot)(f,g_1)\|_{X_d}\lesssim\|(f,g_1)\|_{\DL^{s,\alpha}}
\end{equation}
whenever $N^\sigma L_g(N)\lesssim N^s\Lambda^\alpha$.

For the forcing estimate let $\rho=\sigma-2/3$. The annular
half-wave kernel for the $TT^*$ argument has bound
$CN^3(1+N|t-s|)^{-1}$. For $N|t-s|\ge1$ this follows from
stationary phase in two angles as in Lemma~\ref{focus}, retaining
the power of $|t-s|$ in the Hessian. For shorter times use the
absolute value. Interpolation with unitarity gives cost
$CN^{2/3}|t-s|^{-1/3}$ from $L^{3/2}_x$ to $L^3_x$. The
one-dimensional fractional integration inequality from $L^{6/5}$
to $L^6$ and the $TT^*$ identity give the half-wave bound
$CN^{1/3}$ from $L^2_x$ to $L^6_tL^3_x$.

For $(b,c)=(3,\sigma)$ or $(d,a_d)$ let $T\le\min(1,T_0)$.
If $N\ge1/T$, time H\"older gives
\[
 T^{1/b-1/6} N^{c+1/3}\le T^{1/6}N^{\sigma+1/3}.
\]
If $N\le1/T$, spatial Bernstein and unitarity give
$T^{1/b}N^{c+1/2}\le T^{1/6}N^{\sigma+1/3}$. Both follow from
$c-\sigma=1/b-1/3$. The velocity propagator gains $N^{-1}$.
Use the low spectral block separately, recombine and translate
the interval for each source time. Minkowski gives
\begin{equation}\label{causal}
 \left\|\int_0^t\frac{\sin((t-s)\Pe)}{\Pe}F(s)\dd s\right\|_{X_d}
 \lesssim T^{1/6}\|F\|_{L^1([0,T];H^\rho)} .
\end{equation}
In particular the estimate has been obtained on the causal
triangle itself.

\subsection{Products and the derivative at the origin}
In the cubic case $W^{5/12,3}\subset L^{36/7}$ and three factors
belong to $L^{12/7}\subset H^{-1/4}$ by dual Sobolev embedding.
In the quintic case
\[
 a_5=89/120,\quad \rho=5/24,\qquad
 W^{a_5,3}\subset L^{360/31}\cap W^{5/24,45/7}.
\]
Here $1/3-a_5/3=31/360$ and $1/3-(a_5-\rho)/3=7/45$.
Put the derivative on one factor using \cite[Theorem 1]{GO}.
The other four factors use $L^{360/31}$ and
$4(31/360)+7/45=1/2$. All intermediate exponents in the
two-factor iteration exceed one. Localization in charts with
enlarged cutoffs is valid since the coordinate Bessel potential
norms and the spectral ones are equivalent by the order-zero
parametrix. Time H\"older gives in both cases
\begin{equation}\label{product}
 \left\|\prod_{i=1}^d u_i\right\|_{L^1H^\rho}
       \lesssim\prod_{i=1}^d\|u_i\|_{X_d}.
\end{equation}

For the flat scaling $u_\lambda=\lambda^\beta u(\lambda t,\lambda x)$,
$\beta=2/(d-1)$, both homogeneous solution norms have exponent
$\theta=\beta+\sigma-4/3=\beta+a_d-1-1/d$. The values are
$1/12$ and $1/24$, respectively. The source exponent
$d\beta+\rho-5/2=d\theta$, and $(d-1)\theta=1/6$, in agreement
with \eqref{causal}.

On the ball of radius twice the free norm, \eqref{causal} and
\eqref{product} make the Duhamel map a contraction if
$C d T^{1/6}$ times the radius to power $d-1$ is sufficiently
small. This gives a fixed interval near zero and a data-dependent
one for arbitrary finite norm data. The derivative of the fixed
point equation in the solution variable is invertible there by
a Neumann series. Its nonlinear part is a continuous polynomial,
so the implicit function theorem gives real analyticity.
Uniqueness among $X_d$ solutions follows by the same difference
bound on short subintervals starting at the last common time.

The solution agrees with the classical flow for smooth data on
its whole interval of construction. Indeed, for every positive
even integer $j$,
\[
 \|u^d\|_{L^1H^{j+\rho}}\lesssim_j
 \|u\|_{X_d}^{d-1}\|D_g^j u\|_{X_d}.
\]
For the cubic apply the chart Leibniz rule to $D_g^j(u^3)$ and
place each factor in $L^{36/7}$. A factor with $i$ derivatives
uses interpolation with fraction $i/j$ of the higher norm.
For the quintic use the fractional product estimate at order
$j+\rho$ with one $W^{j+\rho,45/7}$ factor and four $L^{360/31}$
factors. The same time exponents as in \eqref{product} apply.
Commute $D_g^j$ through \eqref{causal}. On a short subinterval
the higher norm term is absorbed using the finite lower norm.
The wave energy bound with the displayed source controls the
next Cauchy data in $H^{1+j+\rho}\times H^{j+\rho}$.
Applied first up to the classical lifespan, this bound on finitely
many subintervals permits continuation. Uniqueness in $X_d$
identifies the two solutions throughout.

Conversely, on each smooth real data ray the derivative at zero
is $W$. A $C^1$ extension forces \eqref{freeX}. Take real and
imaginary parts of the pair
\[
 (D_g^{-\sigma}\psi(\Pe/N)f,
       -i\Pe D_g^{-\sigma}\psi(\Pe/N)f).
\]
The first $X_d$ norm controls the original half-wave at input cost $CN^{s-\sigma}\Lambda^\alpha
\|f\|_3$. Section~\ref{metric} and Lemma~\ref{focus}
therefore give the two infima in Theorem~\ref{nlw}.

\section{Radial data and interactions of shells}\label{shells}

The Euclidean focusing and radial logarithms are in
\cite[Proposition 8.1, Theorem B.1 and Proposition B.2]{O}.
Here both Cauchy data enter the true wave in a hyperbolic ball.
Take compactly supported radial data in a hyperbolic ball with
a fixed positive margin to the edge of a normal chart. Work at
times sufficiently short for finite propagation in this chart.
Writing $S(r)=\sinh r$, the odd extension of $v=S u$ solves
\begin{equation}\label{oned}
 v_{tt}-v_{rr}=-v.
\end{equation}

\begin{lem}\label{rad}
The linear estimate \eqref{freeX} holds for these data with
$s=\sigma,\alpha=1/3$. For the $L^3_{t,x}$ target alone it holds
with $s=0,\alpha=1/3$.
\end{lem}
\begin{proof}
First take smooth radial data $f_*,g_*=-\Delta_g H_*$ supported
in the chart, with $H_*$ also supported there, satisfying
\begin{equation}\label{radnorm}
 \|f_*\|_3+N^{-1}\|\nabla f_*\|_3+N\|H_*\|_3+
     \|\nabla H_*\|_3+N^{-1}\|g_*\|_3\le A .
\end{equation}
Let $F=S f_*$ and $J=S H_*$, extended oddly. In the measure
$dr$ on the line we obtain
\[
 \|F\|_3\lesssim A,\quad \|F'\|_3\lesssim NA,\qquad
 \|J\|_3\lesssim N^{-1}A,\quad \|J'\|_3\lesssim A .
\]
For the terms with $S'$ use
$\int_0^\infty |f_*|^3dr\le27\int_0^\infty r^3|f_*'|^3dr$
by integration by parts and H\"older, and $r^3\lesssim S^2$
on the chart. The same argument applies to $H_*$. The even
compactly supported function
$G(r)=-J'(r)-\int_r^\infty J(s)\dd s$ satisfies $G'=Sg_*$.
In particular $\|G\|_3\lesssim A$ and $\|G'\|_3\lesssim NA$.
This is where the single annular factor $N^{-1}$ on the initial
velocity in the data norm enters.

The zero-potential solution is
\[
 v^0(t,r)=\tfrac12\big((F+G)(t+r)-(F+G)(t-r)\big).
\]
Translation bounds $\sup_t\|v^0(t,\cdot)\|_3$ by $CA$.
Together with the derivative estimate it gives
$\|v^0(\cdot,r)\|_{L^3_t}\lesssim A\min(1,Nr)$.
The one-dimensional sine
kernel has $L^1$ norm equal to the elapsed time. Taking $T^2/2<1/2$
in \eqref{oned} gives $\sup_t\|v(t,\cdot)\|_3\lesssim A$.
By oddness the integral over a source interval can be compared
with its reflection. Their symmetric difference has length at most
$4r$. Hence $|v-v^0|\lesssim Tr^{2/3}A$. It follows that
\[
 \int_0^T\int |u|^3\dd V_g\dd t
 \lesssim A^3\int_0^{C_0} \big(\min(1,Nr)^3+r^2\big)\frac{dr}{r}
 \lesssim A^3\log(2+N).
\]

For the closed manifold take even annular multipliers
$D_g^\sigma\Delta_j$ on displacement and
$\Pe^{-2}D_g^\sigma\Delta_j$ on velocity to construct $H_*$.
Truncate their cosine representations in time by the same smooth
cutoff equal to one near zero and supported inside a quarter of
the margin. Finite propagation preserves radiality and compact
support in the enlarged ball. By integration by parts in the
cosine representation the removed multipliers are bounded by
$C_{B,b}N^{-B}(1+|\lambda|)^{-b}$ for any fixed $B,b$, including
after applying $\Pe^2$ to the second. Indeed the rescaled Fourier
transforms are Schwartz and the removed time variables stay away
from zero. Before truncation \eqref{kernel} gives the derivative
cost $N$ per order. We can thus take in \eqref{radnorm}
\[
 A=C N^\sigma(\|\widetilde\Delta_j f\|_3+
 N^{-1}\|\widetilde\Delta_j g_1\|_3)+C_B N^{-B}\|(f,g_1)\|_{H^{-b}\times H^{-b}}
\]
with a fixed enlargement and sufficiently large fixed $b$.
The same argument applied to $(g_1,\Delta_g f)$ costs one further
power $N$ for the time derivative. The smooth tails are summable.
Use the time interpolation and recombination of
Section~\ref{nonlinear}, or take $\sigma=0$ for the scalar estimate.
This proves the lemma by closure.
\end{proof}

\subsection{A matching shell}
Fix $r_0=T/2$ and $F\in C^\infty_c((-1,1))$ equal to one on
$[-1/4,1/4]$, with $0\le F\le1$. Take
\[
 f=\frac{F(N(r-r_0))}{\sinh r},\qquad
 g_1=\frac{N F'(N(r-r_0))}{\sinh r}.
\]
The free one-dimensional solution is
$F(N(t+r-r_0))-F(N(t-r-r_0))$. The potential term has supremum
at most $(T^2/2)\sup|v|$, so by shortening $T$ its effect is less
than $1/2$. On $2/N<r<T/8$ and $|t+r-r_0|\le 1/(4N)$,
$|v|\ge1/2$. The integral in polar coordinates gives
$\|u\|_3^3\gtrsim_T N^{-1}\log N$.

For $R=2^j\le N$ the identity
$g_1=\diver(f\partial_r)-\coth(r) f$ holds with coefficients
extended smoothly near the shell. Integrating \eqref{kernel} and
its first derivative over the shell gives
\[
 \|\Delta_j f\|_3+R^{-1}\|\Delta_j g_1\|_3\lesssim_T R^{2/3}/N.
\]
Indeed the two-dimensional area at distance $O(1/R)$ contributes
$O(R^{-2})$, the thickness contributes $O(1/N)$, and arbitrary
decay in $R|r-r_0|$ remains. For $R>N$ move powers of
$-\Delta_g$ onto the data to get $C_bN^{-1/3}(N/R)^{2b}$.
Geometric summation therefore bounds the data in $\DL^{0,\alpha}$
by $C_T N^{-1/3}\Lambda^\alpha$ for each fixed real $\alpha$.
For $\sigma>0$ apply $D_g^{-\sigma}$ to both entries and truncate
its cosine representation as in Lemma~\ref{rad}. The removed
part is smoothing, as seen by summing the annular tail estimates.
Its contribution is $O(N^{-1})$ in any fixed smooth norm, using
$\|f\|_1=O(N^{-1})$ and the divergence formula for $g_1$.
This keeps radial support and the lower bound. Differentiating
the nonlinear map at zero proves the necessity of $\alpha\ge1/3$.
Lemma~\ref{rad} and \eqref{causal}--\eqref{product} prove radial
sufficiency, completing Theorem~\ref{nlw}.

\subsection{Different centers}
Here is a class of superpositions for which arbitrary growth in
the number of centers does not increase the logarithmic power.
Take $20a$ smaller than the injectivity radius and centers $x_i$
in a ball of radius $a/10$. Let $r_i=d_g(x,x_i)$, $t_i\in[a,2a]$,
$\Delta=N^{-1}\ll a$. Use any finite number of data pairs
\[
 (f_i,g_i)=\frac{(F_i(r_i),F_i'(r_i))}{\sinh r_i},\qquad
 F_i(s)=A_i\varphi_i((s-t_i)/\Delta),
\]
where $A_i\ge0$, $\varphi_i$ is smooth supported in $(-1,1)$
and $|\varphi_i|+|\varphi_i'|\le1$.
Set $H_i=\{|r_i-t_i|\le10\Delta\}$, $L=\|\sum_i\ind_{H_i}\|_\infty$.

\begin{prop}\label{shellprop}
For independent symmetric signs on $0\le t\le3a$,
\[
 \E\Big\|\sum_i\varepsilon_i W(t)(f_i,g_i)\Big\|_3^3
 \le C_a L\Delta\log(2/\Delta)\sum_i A_i^3 .
\]
If $|t_i-t_j|>d_g(x_i,x_j)+2\Delta$ for $i\ne j$, the bound holds
for every choice of signs with $L$ replaced by one.
\end{prop}
\begin{proof}
First solve the shifted equation with operator
$\partial_t^2-\Delta_g-1$. The solution is
$[F_i(t+r_i)-F_i(t-r_i)]/\sinh r_i$. Use cancellation for
$r_i<\Delta$ to bound its modulus by $C_a(V_i^++V_i^-)$ with
\[
 V_i^\pm=\frac{A_i}{r_i+\Delta}
           \ind_{\{|t-t_i\pm r_i|\le\Delta\}}.
\]
Use the triangle inequality in the sign-index square sum to
separate the two propagation branches. For either fixed branch,
writing $d=d_g(x_i,x_j)$, we claim
\[
 \iint V_i^2 V_j\lesssim_a A_i^2 A_j\log(2/\Delta)
   \frac{\Delta^2}{d+\Delta}\ind_{\{|t_i-t_j|\le d+2\Delta\}}.
\]
The indicator follows from $|r_i-r_j|\le d$. For $d\le\Delta$
use H\"older and the individual cubic integrals in polar
coordinates. Otherwise the hyperbolic cosine rule changes the
polar angle into $r_j$ with integrated volume element
\[
 2\pi\frac{\sinh r_i\sinh r_j}{\sinh d}\dd r_i\dd r_j,
 \qquad |r_i-r_j|\le d\le r_i+r_j .
\]
The time intersection has length at most $2\Delta$ and for fixed
$r_i$ the range of $r_j$ has length at most $4\Delta$. The remaining
integral is bounded by a constant times
$\int_0^{6a}(r_i+\Delta)^{-1}dr_i$, proving the claim.

When the indicator is one,
$|H_i\cap H_j|\gtrsim_a\Delta^2/(d+\Delta)$. For $d\le\Delta$
use a full shell of width $\Delta$. Otherwise take
$|r_i-t_i|\le\Delta$ and intersect $[r_i-d,r_i+d]$ with
$[t_j-10\Delta,t_j+10\Delta]$. The intersection contains an interval
of length $\Delta$, and $r_i+r_j>d$ there. Apply the same volume
formula. Khintchine, followed by
$(\sum V_i^2)^{3/2}\le\sum_{i,j}V_i^2 V_j$ on each branch,
now gives the result by $3 A_i^2 A_j\le 2A_i^3+A_j^3$ and
$\sum_j|H_i\cap H_j|\le L |H_i|$. Under the separation condition
at most one term on each branch is present.

Finally the true wave solves the shifted problem with additional
source equal to minus the true wave. The shifted velocity kernel
is spherical probability average times $\sinh s$, by the radial
mean equation and multiplication by $\sinh s$. It descends from
the cover, is symmetric and preserves constants after division
by $\sinh s$. Its $L^3$ operator norm is at most $\sinh s$.
Young's inequality in time costs $\cosh(3a)-1<1/2$ for small $a$.
Absorb this term before taking expectations.
\end{proof}

If $\int|\varphi_i|^3\ge c>0$, Jensen gives
$\E\|\sum\varepsilon_i f_i\|_3^3\gtrsim_{a,c}\Delta\sum A_i^3$.
The logarithmic weight can also be detected in the data. A smooth
projection below $\eta N$ has output supremum $O_a(\eta A_i)$
by the shell area bound and $L^1$ norm $O_a(\Delta A_i)$. The
part above $CN$ has $L^3$ norm $O_a(C^{-1}\Delta^{1/3}A_i)$
by moving one derivative onto the input in the annular kernels.
Thus a fixed number of middle blocks carry a fixed fraction of
the cubic mass, first taking $\eta$ small and $C$ large.
Jensen on each block and the domination of the $\ell^3$ norm
by the $\ell^2$ norm give
\[
 \E\Big\|\sum_i\varepsilon_i(f_i,g_i)\Big\|_{\DL^{0,1/3}}^3
 \gtrsim_{a,c}\Delta\log(2/\Delta)\sum_i A_i^3.
\]

\section{Open problems}
Can the space-time distribution
of the transverse cover exclude the scalar configuration in Section~\ref{evproof}? For a fixed analytic metric in odd dimensions one may ask
for the optimal dependence of the gain on the type, or for
geometric hypotheses that give the focusing line throughout.
At constant curvature in dimension three the unrestricted
logarithmic threshold still lies between $1/3$ and $2/3$.
Proposition~\ref{shellprop} leaves open the effect of coherent
superposition with many overlapping initial shells. At the varying
metric threshold $\gamma=1/2$ it is also open in this argument
whether a fixed power of the logarithm suffices.

\section*{Contributions}
AI systems wrote the manuscript. Haozun Huang understood parts of the
argument and helped choose the overall research direction. Multiple
AI agents reviewed successive drafts, and scripts checked selected
calculations.

\end{document}